\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[letterpaper,margin=1.13in,headheight=14pt]{geometry}
\usepackage{lmodern,xcolor}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{HTML}{154B62}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Johnny Paglino},pdftitle={An edge law for the 136 classes of an invariant map for G2},pdfsubject={14L24, 14H42, 51E20}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{calculation}[theorem]{Calculation}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}\newcommand{\CC}{\mathbb C}\newcommand{\ZZ}{\mathbb Z}\newcommand{\QQ}{\mathbb Q}

\newcommand{\GL}{\operatorname{GL}}

\title[An edge law for 136 classes]{An edge law for the 136 classes\\ of an invariant map for $G_2$}
\author{Johnny Paglino}
\urladdr{https://github.com/paglijoh-code}
\date{3 January 2027}

\begin{document}
\begin{abstract}
Traceless symmetric $7\times7$ matrices have $13$ parameters up to the action of the group $G_2$ of automorphisms of the octonions. We consider $13$ explicit polynomial invariants and show that a general set of values is taken by exactly $136$ orbits over the complex numbers. The orbits are labelled by vectors over the field with two elements, and their monodromy group is the full orthogonal group $O_8^-(2)$. Our main result is a law for pairs of orbits. An explicit polynomial expression in the two matrices is zero if the labels are orthogonal. Otherwise its square is a constant times $J_xJ_y/J_{x+y}$, where $J$ is the Jacobian determinant of the invariants and $x+y$ is the label of a third orbit. It follows that the $136$ numbers $1/J_x$ are, up to sign and a common factor, the squares of the $136$ even quadratic forms of the Heisenberg group of genus four at one point. The proof uses exact computer calculations over the rationals and modulo primes, and ball arithmetic with rigorous error bounds.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

A system of polynomial equations with finitely many solutions often has more structure than its degree shows. The $27$ lines on a cubic surface carry the relation ``meet or do not meet''. In this paper we study a system of $13$ equations with $136$ solutions. We show that the solutions are
labelled by vectors over the field with two elements, and that the relation between two solutions can be computed from polynomials in the solutions.

The solutions are matrices. Let $C$ be the alternating three-form on $\CC^7$ given by the product of the octonions. Its symmetry group is $G_2$. Let $D$ be a symmetric $7\times7$ matrix with trace zero. Up to the action of $G_2$ such matrices have $27-14=13$ parameters.
Real positive forms in the $\GL(7,\RR)$-orbit of $C$ are, up to rotation, given by positive symmetric matrices up to $G_2$, and the matrices $D$ are the traceless parts of these; see Darp\"o \cite{Da} for normal forms. The simplest invariants of $D$ are the traces $p_i$ of its powers. They give the eigenvalues. A second matrix
$K(D)$, quadratic in $D$, is obtained by contracting two copies of $D$ with two copies of $C$ (Section~\ref{sec:setting}), and gives the further invariants $q_i=\operatorname{tr}(D^iK)$. We take the list
\[
 F(D)=(p_2,\dots,p_7,\;q_1,\dots,q_6,\;H_*)
\]
of $13$ invariants, where $H_*$ has degree $9$. These are the \emph{observations}. A \emph{class} over a point $y\in\CC^{13}$ is a $G_2$-orbit in $F^{-1}(y)$. How many classes are there, and how are they related?

The question arises from the problem of recovering a positive three-form from its critical values on three-planes. Invariants of this kind appear there. We mention this only as motivation. The present paper does not depend on that work, and it is about the complex classes over a general point.

\subsection*{Results}
For a class let $J$ be the Jacobian determinant of $F$ with respect to an invariant volume, normalised in \eqref{eq:normal}. On $\mathbf F_2^8$ we use the symplectic form $[\,,]$ and the quadratic form $Q$ of minus type from Section~\ref{sec:finite}. The set
$\mathcal X=\{x:Q(x)=1\}$ has $136$ elements.

\begin{theorem}\label{main1}
Over a general point of $\CC^{13}$ there are exactly $136$ classes. They can be labelled by the elements of $\mathcal X$ such that the monodromy group is the full orthogonal group $O_8^-(2)$ of $Q$, also if the order of the eigenvalues of $D$ is fixed.
\end{theorem}

This combines Theorems~\ref{thm:degree}, \ref{thm:labels} and~\ref{thm:monodromy}.

The sign $(-1)^{[x,x']}$ of a pair of classes is at first the parity of a theta characteristic on a curve of genus $28$. This is hard to compute. The next theorem says that the sign is visible in a polynomial expression in the two matrices.

\begin{theorem}[Edge law]\label{main2}
There are explicit polynomial invariants $Z_1,\dots,Z_{14}$ and $F_{21}$ of $D$, and an alternating $14\times14$ matrix $\Omega$ whose entries are polynomials in the observations, such that over a general point the numbers
\[
 B_{xy}=Z(x)^t\,\Omega\,Z(y)+3500\,\bigl(F_{21}(x)-F_{21}(y)\bigr)\qquad(x\ne y\in\mathcal X)
\]
satisfy $B_{xy}=0$ if $[x,y]=0$, and
\[
 B_{xy}^2=-\frac{180075}{32}\,\frac{J_xJ_y}{J_{x+y}}\qquad\text{if }[x,y]=1 .
\]
\end{theorem}

This is Theorem~\ref{thm:edge}. In the second case $x+y$ is again in $\mathcal X$. So every negative pair determines a third class. We can find it from the value of $J$, because the $136$ values are different (Corollary~\ref{cor:distinct}). Since $B$ has rank at most $16$, all these numbers together are described by one vector of length sixteen.

\begin{theorem}\label{main3}
Over a general point the numbers $1/J_x$ satisfy $\sum_y(-1)^{[x,y]}J_y^{-1}=16J_x^{-1}$. Their span over the constants has dimension $51$. There is a vector $T\in\CC^{16}$ with
\[
 \bigl(T^tP_{x+o}T\bigr)^2=\pm\frac{J_o}{J_x}\qquad\text{for all }x\in\mathcal X,
\]
where the $P_{x+o}$ are the $136$ symmetric products of Pauli matrices, $o\in\mathcal X$ is a fixed element, and the signs are given by $(-1)^{[x,o]}$.
\end{theorem}

The linear equations are in Theorem~\ref{thm:signed}, and the vector is in Theorem~\ref{thm:vector}. The equations of Theorems~\ref{main2} and~\ref{main3} also hold at one explicit point with integral coordinates, where all $136$ classes are located with certified error bounds (Section~\ref{sec:witness}, Corollary~\ref{cor:witness}).

\subsection*{Outline of the proof}
\emph{The number.} The Hilbert series of the ring of invariants gives the upper bound $172$. At least $36$ of these solutions are lost at null spinors, which leaves $136$. The lower bound comes from $136$ certified solutions at one point (Section~\ref{sec:degree}).

\emph{The labels.} For two classes with the same observations the matrices $D$ and $K$ agree on the diagonal. This gives an orthogonal bundle on a spectral curve, whose theta parity is a deformation invariant. At the explicit point we compute all parities and find the matrix of the form $[\,,]$ (Section~\ref{sec:labels}). The loop around the
branch divisor acts as a transvection, and its conjugates generate the group (Section~\ref{sec:monodromy}).

\emph{The linear relation.} Two polynomial vector fields $v$ and $u$ on the space of matrices descend to $\CC^{13}$. Under them the classes move simultaneously. We find a module of rank $15$ over the ring $S$ of observations, stable under both fields (Section~\ref{sec:module}), and we study the single hypersurface where a class escapes to
infinity (Section~\ref{sec:branch}). The operator $T=\Delta_J Y\Delta_J^{-1}$, with $Y$ the matrix of signs and $\Delta_J$ the diagonal matrix of the $J_x$, is $16$ on this module (Section~\ref{sec:signed}).

\emph{The edge law.} Products of elements of the module give a Gram matrix with constant determinant. Its inverse yields one identity for each pair of classes, which contains finitely many unknown constants. A large linear system modulo a prime bounds the solutions, and three explicit solutions show that the bound is sharp. All of them satisfy a
relation that decides the unknown constants (Section~\ref{sec:edge}).

\emph{The vector.} The square roots in the edge law can be chosen consistently because the monodromy group is large. Then the rank of $B$ gives the vector (Section~\ref{sec:vector}).

Parts of the proof are computer calculations. They are stated as Calculations and listed in Section~\ref{sec:calc}, with the kind of arithmetic that is used. Ball arithmetic is used with rigorous error bounds. The equalities in the theorems are never inferred from numerical agreement.

\subsection*{Relation to earlier work}
The facts on theta characteristics that we use are due to Atiyah \cite{Atiyah} and Mumford \cite{MumfordTheta}. Monodromy groups of enumerative problems are an old subject, surveyed by Sottile and Yahl \cite{SY}. The number $136=2^3(2^4+1)$ is also the number of even theta characteristics of a curve of genus four. The $136$ quadratic forms
$T^tP_iT$ and their squares are classical. Van Geemen \cite{vG} describes the squares as invariant quartics of the Heisenberg group, a space of dimension $51$; see also Oxbury and Pauly \cite{OP}. Benedetti, Bolognesi, Faenzi and Manivel \cite{BBFM} and Gruson, Sam and Weyman \cite{GSW} relate such quartics to
graded Lie algebras. The group
$\operatorname{Sp}_8(2)$ acts irreducibly on this space; see Dalla Piazza and van Geemen \cite[Section~2.6]{DPvG}. In the proof of \cite[Theorem~9.22]{BBFM} it is restricted to the orthogonal group $O_8^+(2)$ of \emph{plus} type, the stabiliser of an invariant quadric, and splits into
the line of the square of this quadric and a representation of dimension $50$. Our group $O_8^-(2)$ has \emph{minus} type, and the space of dimension $51$ spanned by the functions $1/J_x$ is irreducible for it (Theorem~\ref{thm:signed}). We did not find in these works a connection with Jacobians of a polynomial map or with $G_2$-orbits of symmetric matrices. We also do not know a geometric reason for the appearance of genus four here. Pauli matrices and quadratic spaces over $\mathbf F_2$ are treated by Cuypers \cite{Cu}. The binary fact in
Calculation~\ref{calc:pasch} is a special case of \cite[Proposition~5.1]{BCCHP}.

We are not aware of an earlier source for Theorems~\ref{main1}, \ref{main2} and \ref{main3}. This statement is limited by what was read in the search for this paper. Of \cite{BBFM}, Sections 1 to 5 were read for the draft and Sections 7 to 12 by the AI session that refereed it; Section 6 was not read completely. Of \cite{DPvG} only Sections 2.5 and 2.6 were read. The survey \cite{SY} was seen only in its abstract, and \cite{BCCHP}
only through a summary. \cite{Cu,GSW,OP,vG} were read for the most part, but not completely.
\section{Invariants, spinors and two vector fields}\label{sec:setting}

\subsection{Thirteen invariants}

Let
\[
 C=e^{123}+e^{145}+e^{246}+e^{347}+e^{176}+e^{257}+e^{365}
\]
be the octonion form. Its stabiliser in $\GL(7,\CC)$, up to cube roots of unity,
is $G_2$, which preserves the standard bilinear form. All pairings are bilinear,
also over $\CC$. For a symmetric matrix $D$ put
\[
 K(D)_{ij}=\tfrac12\sum_{a,a',b,b'}C_{iab}C_{ja'b'}D_{aa'}D_{bb'} .
\]
From now on $D$ is traceless. Let $R=\CC[\operatorname{Sym}_0(7)]^{G_2}$, graded by degree in $D$,
which we call \emph{weight}. Put
\begin{align*}
 p_i&=\operatorname{tr}D^i\quad(2\le i\le7),\qquad
 q_i=\operatorname{tr}(D^iK)\quad(1\le i\le6),\\
 H_*&=-[z^2]\det(D+zK)-3\operatorname{tr}\bigl(\operatorname{adj}(D)\,dK_D[D^2]\bigr),
\end{align*}
and let $S\subset R$ be the ring generated by these thirteen elements, whose
weights are $2,\dots,7$, $3,\dots,8$ and $9$. We write
$F\!\colon\operatorname{Sym}_0(7)\to\CC^{13}$ for the map with these components.
They are algebraically independent (Section~\ref{sec:degree}), and we call them
the \emph{observations}. A \emph{class} over $y\in\CC^{13}$ is a $G_2$-orbit in
$F^{-1}(y)$.

The ring $R$ is finitely generated and is a unique factorisation domain,
because $G_2$ is connected and has no nontrivial character. For the same reason
$\operatorname{Frac}R$ is the field of invariant rational functions. By the
first cases of the decomposition of $S^n\operatorname{Sym}_0$, or by the Hilbert
series of Section~\ref{sec:degree}, $R_1=0$ and $R_2=\CC p_2$.

\begin{lemma}\label{lem:closed}
An orbit whose $D$ has seven distinct eigenvalues is closed, has dimension
$14$, and is separated by $R$ from every other such orbit. So for general
$y\in\CC^{13}$ the number of classes over $y$ is
$r=[\operatorname{Frac}R:\operatorname{Frac}S]$.
\end{lemma}
\begin{proof}
If the spectrum is simple, the stabiliser in the complex orthogonal group is finite, so the
orbit has dimension $14$. Every point of its closure has the same
characteristic polynomial, hence also an orbit of dimension $14$; so the
closure contains nothing else. Disjoint closed orbits of a reductive group are
separated by invariants. Since $\dim R=27-14=13$, the extension is finite; the
count is the degree of a generically finite dominant map in characteristic zero.
The fibres of $\operatorname{Sym}_0\to\operatorname{Spec}R$ over points with
simple spectrum are single orbits, and a general $y$ has simple spectrum.
\end{proof}

\subsection{The spinor chart}

Let $R_1,\dots,R_7$ (not to be confused with the graded pieces $R_n$ of $R$) be the real skew $8\times8$ matrices of right
multiplication by the imaginary units on the octonions. They satisfy
$R_iR_j+R_jR_i=-2\delta_{ij}$. For $T=\{i<j<k\}$ put $\Gamma_T=R_iR_jR_k$, a
symmetric matrix, and for $s\in\CC^8$ put $C_T(s)=s^t\Gamma_Ts$ and $N=s^ts$.
We read $C(s)$ as an alternating table. At $s_0=(1,0,\dots,0)$ it is $C$.

\begin{lemma}\label{lem:spinor}
\begin{enumerate}
\item The tables $gC$ with $g\in SO(7,\CC)$ are exactly the $C(s)$ with $N(s)=1$,
and $C(s)=C(s')$ with $N(s)=N(s')=1$ only if $s'=\pm s$.
\item $8ss^t=N\,I+\sum_TC_T(s)\Gamma_T$.
\item If $N(s)=0$ and $s\ne0$, then $W=\{v:\sum v_iR_is=0\}$ is a totally
isotropic three-plane and $C(s)$ spans $\Lambda^3W$. This identifies the quadric
$N=0$ in $\mathbf P^7$ with the variety of totally isotropic three-planes.
\end{enumerate}
\end{lemma}
\begin{proof}
$\operatorname{Spin}(7,\CC)$ acts on $\CC^8$ by the group generated by products
of an even number of unit vectors in the $R_i$; $s\mapsto C(s)$ is equivariant.
The level $N=1$ is one orbit, since the real sphere $S^7$ is an orbit of the
compact form and $\{N=1\}$ is irreducible of the same dimension with all
orbits through it open. This gives (i) except for injectivity, which follows from
(ii). The $64$ matrices $I$, $\Gamma_T$, $R_i$, $R_iR_j$ form a basis of the
$8\times8$ matrices, orthogonal for the trace form, and the symmetric ones are $I$ and the
$\Gamma_T$, with $\operatorname{tr}\Gamma_T^2=8$; expanding $ss^t$ gives (ii).

For (iii), anticommutation gives $v^tv\,s=0$ for $v\in W$, so $W$ is isotropic and
$\dim W\le3$. The image of $v\mapsto R_vs$ is isotropic in $\CC^8$ because
$(R_vs)^tR_vs=v^tv\,N=0$; so its dimension is at most four and $\dim W=3$. Now
let $x\in W^\perp$. For $v\in W$, $R_vR_xs=-R_xR_vs-2x^tv\,s=0$, and a spinor
killed by $W$ is a multiple of $s$ (the joint kernel of $W$ has dimension
$8/2^3$). So $R_xs\in\CC s$. In $C(s)(x,y,z)$ with $y,z$ arbitrary, the
alternating product can be written as $R_yR_zR_x$ plus terms with a single
factor $R$. Single factors have zero value $s^tR_us=0$, and $s^tR_yR_zR_xs$ is a
multiple of $s^tR_yR_zs$, which vanishes after alternation since $R_yR_z-R_zR_y$ is
skew. So $C(s)$ is a multiple of the
volume of $W$, nonzero by (ii). The map from the quadric is equivariant under a
group transitive on the target and injective by (ii), between smooth
projective varieties of dimension six, and it is an isomorphism.
\end{proof}

A complex symmetric matrix with distinct eigenvalues has an orthonormal
eigenbasis, unique up to order and signs. In such a basis $D$ becomes
$\operatorname{diag}(d_1,\dots,d_7)$ and $C$ becomes $C(s)$ with $N(s)=1$. So a
class with simple spectrum is a pair $(d,[s])$, $\sum d_i=0$, $N(s)\ne0$, up to
signed permutations of the seven axes lifted to spinors. The signed
permutations that fix the order act on $[s]$ by the group $E$ of order $64$
formed by the even products of the $R_i$. In this chart
\begin{equation}\label{eq:k}
 K_{ii}=\frac{\widehat k_i}{N^2},\qquad
 \widehat k_i=\sum_{a<b}d_ad_bC_{iab}(s)^2,\qquad
 q_m=\sum_id_i^mK_{ii}.
\end{equation}
Since $\sum_{i}C_{iab}^2=N^2$ for $a\ne b$, also
$\sum_iK_{ii}=\sum_{a<b}d_ad_b=-p_2/2$. By a Vandermonde inversion the
observations other than $H_*$ determine the $d_i$ and the $K_{ii}$.

We shall also use translations. The formulas for $K$ and $H_*$ make sense for all symmetric matrices. Since $\sum_{a,b}C_{iab}C_{jab}=6\delta_{ij}$,
and $\sum_{a,a',b}C_{iab}C_{ja'b}D_{aa'}=\operatorname{tr}(D)\delta_{ij}-D_{ij}$,
\begin{equation}\label{eq:shift}
 K(D+cI)=K(D)-cD+3c^2I,\qquad H_*(D+cI)=H_*(D)+\sum_{k=1}^9c^k\,h_k(D)
\end{equation}
for $\operatorname{tr}D=0$, where the $h_k$ are polynomials in the observations of weight $9-k$; the program \texttt{shift.py} verifies the second statement. So the observations of $D$ are equivalent to the traces
$\operatorname{tr}D'^{\,i}$, $\operatorname{tr}D'^{\,i}K(D')$ and $H_*(D')$ of $D'=D+cI$, where $c$ is a fixed number or a function of the eigenvalues. Several programs use $D'=D-d_1I$.

\subsection{Two vector fields}

Put
\[
 V=[3D^2+K]_0,\qquad U=[DK+KD-2D^3]_0,
\]
where $[\,\cdot\,]_0$ is the traceless part. These are $G_2$-equivariant
polynomial vector fields on $\operatorname{Sym}_0$. We use the multiples
$v=14V$ and $u=7U$.

\begin{calculation}\label{calc:descent}
$v$ and $u$ preserve $S$: for each observation $f$, $vf$ and $uf$ are polynomials
with rational coefficients in the thirteen observations. For instance
$vp_2=84p_3+28q_1$.
\end{calculation}

Let $X=\{(d,s):\sum d_i=0,\ N(s)=1\}$, and let $\pi\colon X\to\CC^{13}$ be the
observation map in the chart. Let $\mathrm{vol}_{13}=dp_2\wedge\dots\wedge dH_*$ and
\[
 \mu=\prod_{i<j}(d_i-d_j)\,\mathrm{vol}_d\wedge\mathrm{vol}_{\{N=1\}},\qquad
 \pi^*\mathrm{vol}_{13}=J\,\mu ,
\]
where the second volume is the contraction of $ds_1\wedge\dots\wedge ds_8$ with the
radius. In projective coordinates with one entry of $s$ equal to one,
\begin{equation}\label{eq:mu}
 \mu=\mathrm{const}\cdot\prod_{i<j}(d_i-d_j)\,
 \frac{\mathrm{vol}_d\wedge dx_1\wedge\dots\wedge dx_7}{N^4}.
\end{equation}
An even signed permutation of the axes preserves $\mu$, since its spin lift has
determinant one; an odd permutation is made proper by changing the sign of an
axis, and then the Vandermonde factor compensates the orientation of the
$d$-space. So $J$ is a function on classes, $J\in\operatorname{Frac}R$.

The constant in $\mathrm{vol}$ matters only for numerical constants such as the one in Theorem~\ref{thm:edge}. We fix it by
\begin{equation}\label{eq:normal}
 J=2\prod_{i<j}(d_j-d_i)\cdot N^4\,
 \det\frac{\partial(K_{11},\dots,K_{66},H_*)}{\partial(x_1,\dots,x_7)}
 \qquad\text{at }s=(1,x_1,\dots,x_7).
\end{equation}
This agrees with the definition up to a constant factor: $\det\partial(p_2,\dots,p_7)/\partial(d_1,\dots,d_6)$ and
the determinant of $(q_1,\dots,q_6)$ in $(K_{11},\dots,K_{66})$ for constant $d$ and $\sum_iK_{ii}$
are both constant multiples of $\prod_{i<j}(d_i-d_j)$. The sign on the right changes with an odd permutation of
the axes together with the lift, so \eqref{eq:normal} is independent of the order.

\begin{lemma}\label{lem:J}
$J$ is regular and nonzero at a class with simple spectrum exactly when $F$ is
submersive there. It is homogeneous of weight $42$, and
\[
 vJ=0,\qquad uJ=-182\,p_2J .
\]
\end{lemma}
\begin{proof}
The first claim is the definition. The weights of the observations add up to
$69$ and $\mu$ has weight $21+6$. Let $Z$ be one of the fields $v,u$, lifted to
$X$ through an orthonormal eigenframe. The Lie derivative of the defining
identity gives
$Z\log J=\operatorname{div}Z|_{\CC^{13}}-\operatorname{div}_\mu Z$. Euclidean
volume on $\operatorname{Sym}_0$ is the product of
$\prod(d_i-d_j)\,\mathrm{vol}_d$ and the invariant volume on frames, and the
frames with a given table form a $G_2$-orbit. So $\operatorname{div}_\mu Z$ is the Euclidean
divergence of $Z$ on $\operatorname{Sym}_0$, an invariant of weight one for $v$
and two for $u$: zero and a multiple of $p_2$. The same holds on $\CC^{13}$ by
weights. To find the multiple for $U$, take the trace of its derivative at a
diagonal $D$ on all symmetric matrices first. The explicit $D$ in $DK+KD$
contributes $8\operatorname{tr}K=-4p_2$; the dependence through $K$ contributes
$-\sum_{i<j}(d_i+d_j)\sum_kd_kC_{ijk}^2=-2e_2(d)=p_2$, where we used
$\sum_kC_{ijk}^2=1$ and $\sum_{i<j,\,k}d_id_kC_{ijk}^2=e_2(d)$; the cubic term
contributes $-6p_2$ from the diagonal entries and $-11p_2$ from the others. The scalar direction, to be
removed, contributes $(2\operatorname{tr}K-8p_2)/7=-\tfrac97p_2$. The sum is
$-\tfrac{131}7p_2$. On $\CC^{13}$ the divergence of $u$, read off from
Calculation~\ref{calc:descent} by \texttt{module.py}, is $-313p_2$, and $v$ has divergence zero. The difference is
$-313+131=-182$.
\end{proof}

\begin{lemma}\label{lem:transverse}
The discriminant hypersurface of $\operatorname{Sym}_0$ is irreducible and $V$ is not tangent to it.
Consequently $v$ is transverse, at a general point, to the hypersurface of
$\CC^{13}$ where the polynomial with power sums $0,p_2,\dots,p_7$ has a double root.
\end{lemma}
\begin{proof}
Its general point has one null eigenline; the pairs (null line, matrix with that
eigenline) form a vector bundle over a smooth quadric, so the hypersurface is irreducible.
Let $z=e_1+\mathrm ie_2$ and let $D$ be $zz^t$ on the first two axes and
diagonal on the rest with distinct nonzero entries $d_3,\dots,d_7$ of sum zero.
At $D$ the derivative of the discriminant in the direction $A$ is a nonzero
multiple of $z^tAz$. Here $z^tD^2z=0$, and $z^tKz$ has no term involving the
first block, because $C$ is alternating and $z$ is contracted twice. The four
relevant pairs give $z^tKz=(d_4-d_7)(d_5-d_6)\ne0$.
\end{proof}

\subsection{The Fano diagonal}

If $s=s_0$ the matrix $D$ is diagonal in the basis $e_i$ and stays so under $V$
and $U$. We call this six-dimensional space the \emph{Fano diagonal}. The seven
terms of $C$ are the lines $L$ of a projective plane. For a point $i$ let
$D_i$ be the product of $d_j-d_k$ over the three lines $\{i,j,k\}$ through $i$.
For a line $L$ and $i\in L$ let $\beta_{i,L}$ be the sum of $d_jd_k$ over the
two lines $\{i,j,k\}\ne L$, and put
\[
 P_L=\det\bigl[(1,\ d_i,\ \beta_{i,L})\bigr]_{i\in L},\qquad P=\prod_LP_L,
\]
so $P$ has degree $21$. Near the diagonal use the coordinates $(d,x)$ with
$s=(1,x)$ up to scale.

\begin{lemma}\label{lem:diagonal}
\begin{enumerate}
\item The $P_L$ are irreducible over $\CC$ also after imposing $\sum d_i=0$, and pairwise not proportional. On the
diagonal
\[
 V\log P_L=-2\sum_{i\in L}d_i,\qquad
 U\log P_L=-2p_2-2\sum_{\{i,j\}\subset L}d_id_j .
\]
\item To first order in $x$ the seven $x_i$ move separately, with
\[
 V\log(x_iD_i)=-6d_i,\qquad U\log(x_iD_i)=-\tfrac52p_2+3(d_i^2-K_{ii}).
\]
\item The functions $y_i=x_i^2D_i^2P\prod_{L\ni i}P_L^{-3}$ have weight zero
and are constant for this first-order motion.
\item Let $g$ be a nonzero, possibly multivalued, analytic function on an open
subset of the diagonal, homogeneous of weight zero, with $V\log g=0$ and
$U\log g=\kappa p_2$ for a constant $\kappa$. Then $g$ is constant.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The formulas are polynomial identities, checked by \texttt{diagonal.py}. Before
imposing $\sum d_i=0$, $P_L$ is linear in the three variables on $L$, with
coefficients the three differences of the $\beta_{i,L}$, and each of these is a product
of two differences of the other four variables. The three coefficients have no common factor and
$P_L$ has no constant term in these variables, so it is irreducible. It is invariant under
translation of all $d_i$, which gives the statement on $\sum d_i=0$. For different lines
the outside variables differ.

(ii) The diagonal sign changes that preserve $C$ act on $x_1,\dots,x_7$ by
seven different characters and trivially on $d$, so the linear part is
diagonal. Let $\{1,j,k\}$ be a line. If $s$ moves by the angle $\theta$ in the plane of $s_0$ and
$x_1$, the frame turns by $\pm2\theta$ in the plane $jk$, and the linear term of $K_{jk}$ is
$\pm2D_1x_1/(d_j-d_k)$. An eigenframe of a matrix moving with velocity $A$
turns in the plane $jk$ with speed $A_{jk}/(d_k-d_j)$. This gives the rates
$-D_1\sum(d_j-d_k)^{-2}$ for $V$ and $-D_1\sum(d_j+d_k)(d_j-d_k)^{-2}$ for $U$,
the sums over the three lines through $1$. Adding the derivative of $\log D_1$
gives (ii). The signs, and both formulas for all $i$, are confirmed
by \texttt{diagonal.py} from the definitions at four rational points.

(iii) Sum over lines. Since $\sum_{L}\sum_{i\in L}d_i=3\sum d_i=0$ and
$\sum_{L\ni i}\sum_{j\in L}d_j=2d_i$, $V\log y_i=-12d_i+6\cdot2d_i=0$. Since
$\sum_{L\ni i}\sum_{\{j,k\}\subset L}d_jd_k=-d_i^2+K_{ii}$ and $\sum_LU\log P_L=-14p_2-2e_2=-13p_2$,
\[
 U\log y_i=-5p_2+6(d_i^2-K_{ii})-13p_2+18p_2+6(K_{ii}-d_i^2)=0 .
\]

(iv) If $X$ and $Y$ are fields with $X\log g=a$ and $Y\log g=b$, then
$[X,Y]\log g=Xb-Ya$. Apply this to iterated brackets of $V$ and $U$, and add the
Euler field, for which the value is zero. At
$d=(-28,-21,-14,-7,7,28,35)$ the resulting fields span the
six-dimensional tangent space, and a linear combination of them vanishes while
the same combination of their values on $\log g$ is a nonzero multiple of $\kappa$. Since brackets are polynomial,
this persists near a general point, so $\kappa=0$, and then $g$ is locally
constant.
\end{proof}
\section{There are exactly 136 classes}\label{sec:degree}

\begin{theorem}\label{thm:degree}
The thirteen observations are algebraically independent, and
$r=[\operatorname{Frac}R:\operatorname{Frac}S]=136$. A general point of
$\CC^{13}$ has exactly $136$ classes above it.
\end{theorem}

The upper bound compares the growth of $R$ with that of $S$. This gives $172$.
A perturbation of four observations then produces $36$ additional solutions
near infinity, and the same growth bound applies to the perturbed map. The
lower bound is a list of $136$ certified solutions.

\subsection{Growth of the ring of invariants}

\begin{proposition}\label{prop:volume}
Put $w=(2,\dots,7,3,\dots,8,9)$, so $\prod w_j=914457600$. Then
\[
 \lim_{t\to1^-}(1-t)^{13}\sum_n\dim R_n\,t^n=\frac{43}{228614400}
 =\frac{172}{\prod w_j}.
\]
Let $f_1,\dots,f_{13}\in R$ be homogeneous, algebraically independent and of weights $w_j$, and
let $T=\CC[f_1,\dots,f_{13}]$. Then $[\operatorname{Frac}R:\operatorname{Frac}T]\le172$.
\end{proposition}
\begin{proof}
The Weyl integration formula for the compact group gives the series as an
integral over the two-dimensional torus with angles $x,y$. The seven-dimensional representation has the weights $0$ and
$\pm x,\pm y,\pm(x+y)$, the short roots; the long roots are $\pm(x-y)$,
$\pm(2x+y)$, $\pm(x+2y)$. In $\operatorname{Sym}_0$ the weight zero has
multiplicity three, a short root two, a doubled short root and a long root one.
A pair of weights $\pm\theta$ contributes
$((1-t)^2+4t\sin^2(\theta/2))^{-1}$, a pair of roots contributes
$4\sin^2(\theta/2)$ to the numerator, and the Weyl group has order $12$. Put
$\delta=1-t$ and rescale the angles by $\delta$. The exponents are $3$ from weight zero and
$3\cdot4$ from the short factors, minus $2$ from the area; the long roots cancel. The total is $13$, and the limit
is
\[
 \frac1{12(2\pi)^2}\int_{\RR^2}
 \prod_{u=x,\,y,\,x+y}\frac{u^2}{(1+u^2)^2(1+4u^2)}
 \prod_{u=x-y,\,2x+y,\,x+2y}\frac{u^2}{1+u^2}\;dx\,dy .
\]
For $t>\frac12$ the long factors are at most two, the short factors times
$\delta^4$ are bounded, and those for $x$ and $y$ are at most a constant times
$(1+x^2)^{-1}$ and $(1+y^2)^{-1}$; to see this bound the doubled weight by
$\delta^{-2}$ and use $|\sin(\theta/2)|\ge|\theta|/\pi$ on $[-\pi,\pi]$. So
dominated convergence applies. The integral is a double residue:
\texttt{volume.py} closes both contours in a half-plane, using exact
rational functions, and returns $43/228614400$.

For the second statement, let $m$ be the degree of the field extension, finite because both sides
have transcendence degree $13$. The ring obtained from $R$ by inverting the
nonzero elements of $T$ is a domain of finite dimension over $\operatorname{Frac}T$, hence
equals $\operatorname{Frac}R$, and is spanned by homogeneous elements of $R$.
Choose $m$ of them independent over $T$. They generate a free graded submodule
of $R$, whose series has the normalised limit $m/\prod w_j$. So $m\le172$.
\end{proof}

\subsection{Thirty-six solutions near infinity}

Put $Q_j=q_{j-2}$ for $3\le j\le8$ and $Q_9=H_*$, so the index is the weight.
For symmetric $A,B$ let $K(A,B)$ be the polarisation with $K(A,A)=2K(A)$, and
for $6\le j\le9$ let $G_j=\operatorname{tr}\bigl(D\,K(D^2,D^{j-3})\bigr)$, an
element of $R_j$. For constants $v_6,\dots,v_9$ and a parameter $\eta$ consider
the map $F_\eta$ with components $p_2,\dots,p_7$, $Q_3,Q_4,Q_5$ and
$Q_j+\eta v_jG_j$ for $6\le j\le9$. For $\eta\ne0$ small, $F_\eta$ is dominant, and Proposition~\ref{prop:volume}
bounds its degree by $172$.

We use a frame of $\CC^7$, indexed by $0,\dots,6$, whose Gram matrix is
antidiagonal with entries $(1,1,1,-1,1,1,1)$, and a table $C^0$ with
\[
 C^0_{306}=C^0_{351}=C^0_{342}=C^0_{054}=1,\qquad C^0_{612}=2,
\]
all other triples being zero up to alternation. This is the octonion form in
another basis: the Clifford matrices built from $C^0$ satisfy the Clifford relations, and the
octonion algebra over $\CC$ is unique. A spinor is written
$s=(e,a,b,c,d,f,g,h)$ and has
\[
 N(s)=2ah+2bg+2cf-d^2+e^2 .
\]
In this frame the point $s=(0,\dots,0,1)$ is null, and its plane is
$W=\langle e_4,e_5,e_6\rangle$. Write a hat for an invariant computed with the
raw table $C(s)$ instead of $C(s)/N$. The equations for $F_\eta=(p,u)$, with
denominators cleared, are
\begin{equation}\label{eq:cleared}
\begin{aligned}
 &\widehat Q_j+\eta v_j\widehat G_j=u_jN^2\quad(3\le j\le8),\qquad
 \widehat Q_9+\eta v_9N^2\widehat G_9=u_9N^4,
\end{aligned}
\end{equation}
with $v_3=v_4=v_5=0$.

\begin{lemma}\label{lem:rankzero}
For general $(p,u,v)$ and all small $\eta\ne0$ the map $F_\eta$ has, over
$(p,u)$, at least $35$ distinct nondegenerate classes whose spinor tends to a
null spinor with $D|_W=0$ as $\eta\to0$.
\end{lemma}
\begin{proof}
Let $A$ have first superdiagonal $(1,1,-1,1,1,1)$ and other entries zero, and put
$D=A+\sum_{j=2}^7t_j(A^t)^{j-1}$. This is self-adjoint for the Gram matrix and
traceless, and the corresponding quadratic form vanishes on $W$. Give $t_j$ the weight $j$, the variables
$a,b,c,d,f,g,h$ the weights $-3,-2,-1,0,1,2,3$ and $e$ the weight $0$. A
diagonal change of frame that preserves the Gram matrix and $C^0$ turns $D(t)$ into
$\lambda^{-1}D(\lambda^jt_j)$. So each expression of weight $j$ in $D$ is homogeneous of
total weight $j$ in these variables. In particular $p_j$ is a nonzero multiple $j(8-j)$ of
$t_j$ plus a polynomial in the earlier $t_i$, and the $t_j$ may be used in place of the $p_j$.

Put $a=1$. The degree in $h$
of $\widehat Q_j$ is at most two for $j\le8$ and at most four for $j=9$, and
that of $\widehat G_j$ is at most three. Indeed the spin variables have
weight at least $-3$. In a quartic, $h^4$ has weight $12>9$; a term with $h^3$ has spin weight at least
six, so for $j\le8$ its coefficient involves only $1$ and $t_2$, and the only term with $t_2$ is $t_2ah^3$. In the
octic $\widehat Q_9$, powers from $h^6$ on are excluded by weight and a term with $h^5$ has the form $h^5y$,
$t_2a^2bh^5$ or $t_3a^3h^5$ with $y$ free of the $t_j$. The remaining coefficients vanish by evaluation at
$D=A-(A^t)^6$ and at $D=A+A^t+(A^t)^2$, done in \texttt{escape.py}. Substitute $h=z/\eta$, divide
the first six equations \eqref{eq:cleared} by $h^2$ and the last by $h^4$. Since
$N=2h+O(1)$, the equations become regular at $\eta=0$ for $z\ne0$ and there read
\[
 [h^2]\widehat Q_j+v_jz\,[h^3]\widehat G_j=4u_j\ (3\le j\le8),\qquad
 [h^4]\widehat Q_9+4v_9z\,[h^3]\widehat G_9=16u_9 ,
\]
seven equations in $b,c,d,e,f,g,z$. For $D=A-(A^t)^6$, whose
spectrum is simple, and explicit integers $u,v$ these have $35$ distinct nondegenerate
solutions with $z\ne0$ over an algebraic closure of the field with $32003$ elements. Here \texttt{escape.py} eliminates four variables with constant pivots and
represents the others by a squarefree polynomial of degree $35$; it then checks the solutions, the Jacobian and $z\ne0$ directly modulo this polynomial. By Hensel's lemma these solutions lift to
characteristic zero, for the same $u,v$. Nondegenerate solutions persist for nearby parameters, so $35$ such
solutions exist for parameters in an open set, and the set of parameters
with at least $35$ of them is constructible, so it contains a nonempty Zariski open set. By the
implicit function theorem each continues to small $\eta\ne0$.

It remains to see that the classes are distinct. For fixed $D$ with simple spectrum the
only identifications are by the finite group of orthogonal matrices commuting
with $D$. If one of these identified two of the solutions for a sequence
$\eta\to0$, one fixed element $\epsilon$ would do so infinitely often and would
preserve the limit $W$. At the chosen $D$,
$W\cap D^{-1}W\cap D^{-2}W=\langle e_6\rangle$, and $e_6$ is a cyclic vector of
$D$. So $\epsilon$, which commutes with $D$ and preserves this line, is
$\pm1$. It acts on tables by $\pm1$. By Lemma~\ref{lem:spinor}(ii), which
holds in any frame, no two
normalised tables $C(s)/N(s)$ are opposite, since the sum of two normalised
matrices $ss^t/N$ would be $\frac14I$, of rank eight. So $\epsilon=1$.
These conditions are open in $D$.
\end{proof}

\begin{lemma}\label{lem:rankone}
For general $(p,u,v)$ and all small $\eta\ne0$ there is one more nondegenerate class of
$F_\eta$ over $(p,u)$ whose spinor tends to a null spinor where $D|_W$ has rank one.
\end{lemma}
\begin{proof}
Let both $D$ and $s$ vary in a chart with $13$ coordinates $w_0,\dots,w_{12}$:
the matrix of the quadratic form of $D$ is an integral matrix $B_0$ plus a linear form in $w_4,\dots,w_{12}$, listed in
\texttt{escape.py}, with restriction $\operatorname{diag}(1,0,0)$ to $W$
throughout the chart, and
\[
 s=\bigl(\eta(1+w_0),\ \eta(1+w_1),\ \eta w_2,\ 0,\ 0,\ \eta(2+w_3),\ 0,\ 1\bigr).
\]
At $\eta=0$ the matrix $\widehat K$ vanishes identically, because its entries
are combinations of the $2\times2$ minors of $D|_W$. So, with $N=2\eta(1+w_1)+O(\eta^2)$, the first six
equations \eqref{eq:cleared} are divisible by $\eta$ and the seventh by
$\eta^2$. The prescribed values $u_j$ enter only in higher order. After division, and with the equations $p_j(D)=p_j(D_0)$, where $D_0$ belongs to $B_0$, the origin is a
solution at $\eta=0$ for $v=(1,-8,1,v_9)$ and all $u,v_9$. The Jacobian determinant with respect to
$w$ at this point is $1329969264957849600$; the program works over $\QQ$. The rest is as in Lemma~\ref{lem:rankzero}.
\end{proof}

\begin{proposition}\label{prop:upper}
$r\le136$.
\end{proposition}
\begin{proof}
Choose $(p,u,v)$ general for both lemmas and such that $F$ has $r$
nondegenerate classes over $(p,u)$. For small $\eta\ne0$ these $r$ classes persist for
$F_\eta$ and stay bounded in an ordered eigenframe of $D$. The $36$ others have
spinors tending to null spinors, with planes on which $D$ has rank zero or one.
The finite group of signs cannot identify solutions of different kinds. So
$F_\eta$ has at least $r+36$ nondegenerate classes over $(p,u)$; these persist
near $(p,u)$, and $r+36\le172$ by Proposition~\ref{prop:volume}.
\end{proof}

\subsection{A target with 136 certified classes}\label{sec:witness}

Take $d=(-3,-2,-1,0,1,2,3)$, so that $d_3=0$. Put
$\Pi=\prod_{i\ne3}d_i=-36$, $t_{abc}=s^tR_aR_bR_cs$ and
\begin{gather*}
 K'_{ij}=\sum_{a<b}d_ad_bt_{iab}t_{jab},\qquad
 T'=\sum_{a<b}d_ad_b(d_a+d_b)t_{3ab}^2,\\
 f(s)=\Bigl(s^ts,\ (K'_{ii})_{i=0,1,2,4,5,6},\
 \sum_{j\ne3}\frac{\Pi}{d_j}(K'_{3j})^2-3\Pi N^2T'\Bigr).
\end{gather*}

\begin{lemma}\label{lem:eight}
At this $d$ and for fixed $N=s^ts\ne0$, the level sets of $f$ and of the seven
observations $q_1,\dots,q_6,H_*$ coincide, and the two differentials along $s^ts=N$ have the same rank.
\end{lemma}
\begin{proof}
Here $K'=N^2K$. By~\eqref{eq:k} the trace of $K$ is known, so the six numbers $K'_{ii}$ give the
seventh, and by Vandermonde inversion the $K_{ii}$ and $q_1,\dots,q_6$
determine each other linearly. The coefficient $[z^2]\det(D+zK)$ is
$\sum_{i<j}(K_{ii}K_{jj}-K_{ij}^2)\prod_{k\ne i,j}d_k$, and only the pairs
containing the index $3$ survive; for $\{3,j\}$ the product is $\Pi/d_j$. The adjugate of $D$ has the single
entry $\Pi$ at $(3,3)$, and $dK_D[D^2]_{33}=\sum_{a<b}d_ad_b(d_a+d_b)C_{3ab}^2=T'/N^2$.
So the last entry of $f$ is $N^4H_*$ plus a polynomial in the $K_{ii}$.
\end{proof}

\begin{proposition}\label{prop:lower}
For $d=(-3,-2,-1,0,1,2,3)$ and the target
\[
 b=(172,\,89196,\,133092,\,170056,\,-226680,\,-146140,\,-121528,\,306784789056)
\]
the equation $f(s)=b$ has at least $136$ solutions that are nondegenerate and pairwise
inequivalent under the signed changes of frame. So $r\ge136$.
\end{proposition}
\begin{proof}
The target is $f$ at $s=(4,-9,8,-1,0,-1,3,0)$. For each of $136$ approximate
solutions $x$, given in \texttt{data/seeds.txt} and refined to ninety digits, \texttt{witness.py} computes an
approximate inverse $A$ of the differential and verifies in exact Gaussian
rational arithmetic
\[
 \|x\|<150,\qquad\|A\|<10^{12},\qquad\|f(x)-b\|<10^{-70},\qquad
 \|I-Af'(x)\|<\tfrac14 .
\]
Here $|a+\mathrm ib|$ is replaced by $|a|+|b|$, vectors have the maximum norm and
matrices the largest row sum. The absolute values of the coefficients of any
entry of $f$ add up to less than $10^{14}$, so on the ball of radius $151$ the differential
has Lipschitz constant below $56\cdot10^{14}\cdot151^6<10^{30}$. On the ball of
radius $10^{-50}$ about $x$ the map $s\mapsto s-A(f(s)-b)$ then contracts by a
factor below $\frac12$ and moves the centre by less than $10^{-58}$. So it has
a unique fixed point there, which is a nondegenerate solution. For
any two of the centres some $t_{abc}^2$ differs by more than one. These squares
are invariant under the $64$ sign changes, which are the only identifications
as the spectrum is simple and ordered, and they vary by less than
$10^{-40}$ on the balls. So the solutions are
inequivalent. By Lemma~\ref{lem:eight} they are nondegenerate classes of $F$.
Nondegenerate classes persist for all nearby targets. In particular $F$ is
dominant, the observations are independent, and $r\ge136$.
\end{proof}

Propositions~\ref{prop:upper} and~\ref{prop:lower} prove
Theorem~\ref{thm:degree}. We call the target of Proposition~\ref{prop:lower}
the \emph{witness}. Since $r=136$, the list there is complete for nondegenerate classes: an
additional one would persist and make $r$ larger.
\section{Labels from theta characteristics}\label{sec:labels}

The $136$ classes over a general point can be compared in pairs: two classes
with the same observations define a point of order two on the Jacobian of a curve
attached to the observations. The parity of a theta characteristic turns this
into a bit. In this section we show that these bits are the values of a
symplectic form on $136$ vectors of $\mathbf F_2^8$.

\subsection{An octic attached to the observations}

Let $(d,s)$ represent a class with simple spectrum, $N(s)=1$. For a set
$m\subset\{1,\dots,7\}$ let $R_m$ be the product of the $R_i$, $i\in m$, in
increasing order, and put $\rho_m=\prod_{i\in m}\sqrt{t+d_i}$. Define
\[
 B(t)=\sum_{|T|=3}C_T(s)\,\rho_{T^c}\,\Gamma_T,\qquad
 \chi(t,y)=\det(y-B(t)).
\]
This is a symmetric matrix. Changing the sign of $\sqrt{t+d_i}$ changes the sign
of the terms with $i\notin T$, which is conjugation by $R_i$. So $\chi$ is a
polynomial in $t$ and $y$, and the coefficient of $y^{8-j}$ has degree at most
$2j$ in $t$. It is unchanged by signed permutations of the axes.

\begin{calculation}\label{calc:octic}
The coefficients of $\chi$ are polynomials in the thirteen observations.
\end{calculation}
The coefficient of $y^{8-j}t^{2j-n}$ is an element of $R$ of weight $n\le16$,
because it is a polynomial in $C$ and $D$ that depends only on the class. The
program \texttt{octic.py} proposes an element of $S$ for the traces
$\operatorname{tr}B^k$, $k\le8$, and proves equality by exact evaluation at a
set of rational points that separates $R_{15}$ and $R_{16}$. This set also
separates the lower $R_n$: multiply by a power of $p_2$, or by $p_3$ and a power of $p_2$.
Consequently all classes over one point $y_0\in\CC^{13}$ have the same octic.

\begin{lemma}\label{lem:infinity}
With $x=1/t$ and $\sqrt{t+d_i}\sim\sqrt t$,
\[
 t^{-2}B(t)=8ss^t-I+2x\sum_id_i\bigl(ss^t-(R_is)(R_is)^t\bigr)+O(x^2).
\]
Near $t=\infty$ there is one sheet $o$ with $y=7t^2+\dots$, and there are seven
sheets with $y=-t^2-2d_it+\dots$. All eight are
analytic in $x$, with analytic orthonormal eigenvectors whose values at $x=0$
are $s$ and the $R_is$.
\end{lemma}
\begin{proof}
The leading term is Lemma~\ref{lem:spinor}(ii). The coefficient of $x$ is
$\frac12\sum_id_i\sum_{T\not\ni i}C_T\Gamma_T$. Conjugation by $R_i$ fixes
$\Gamma_T$ for $i\in T$ and changes its sign otherwise, so the inner sum is half of the difference of
$8ss^t$ and $8(R_is)(R_is)^t$. (Recall $\sum d_i=0$; the term with $ss^t$ is zero.) The
vectors $s$, $R_is$ are orthonormal. The eigenvalue $7$ is simple. On its
orthogonal complement subtract the scalar $-1$ and divide by $x$; the result has distinct
eigenvalues $-2d_i$ at $x=0$.
\end{proof}

\begin{lemma}\label{lem:curve}
For a general point of $\CC^{13}$ the affine curve $\chi=0$ is smooth and
irreducible. Its smooth completion $X$ has genus $28$ and eight points over $t=\infty$. Over
$t=-d_i$ there are exactly four points $Z_i$, all simply ramified. If $D_\infty$ is the sum of the
points at infinity, then
\[
 L=\mathcal O_X(3D_\infty+3o)
\]
satisfies $L^{\otimes2}\cong\omega_X$.
\end{lemma}
\begin{proof}
At infinity seven differences of roots have a double pole and $21$ a simple
one, so the discriminant of $\chi$ has degree $2(14+21)=70$. At $t=-d_i$ the
matrix $B$ commutes with $R_i$. The eigenspaces of $R_i$ for $\pm\sqrt{-1}$ are
isotropic and dual to each other, and the two blocks of $B$ are transposes of each other; so
$\chi(-d_i,y)$ is the square of a quartic. If the quartic is squarefree, the discriminant
vanishes there to order at least four. At the witness of Section~\ref{sec:witness} the program
\texttt{parity.py} finds, modulo a prime, that the seven quartics are squarefree, that the
discriminant is divisible by $\prod(t+d_i)^4$ exactly, and that the quotient of
degree $42$ is squarefree and prime to this product. These properties hold then in characteristic
zero and for general observations, since the degree $70$ is the largest possible.

If $k$ roots come together at a point of the $t$-line, the discriminant of the local factor
has order at least $k-1$, and order one for $k=2$ means a smooth point with simple
ramification. So the $28+42$ zeros of the discriminant account for $70$ simply ramified
smooth points. If $\chi=\chi_1\chi_2$ with degrees $a,b>0$ in
$y$, the resultant of the factors is a polynomial in $t$ that grows at least as $t^{ab}$, hence has a
zero; there the affine curve is singular, a contradiction. Riemann--Hurwitz gives
$2g-2=-16+70=54$. The differential $dt/\partial_y\chi$ has no zeros or poles on the smooth affine
curve. At $o$ the denominator has a pole of order $14$, at the other points at
infinity one of order $2+6=8$, and $dt$ has a double pole. So its divisor is $6D_\infty+6o$.
\end{proof}

\subsection{Two classes give a point of order two}

Let $a,b$ be classes over the same point $y_0$. Suppose that the spectrum is simple and that the conclusions of
Lemma~\ref{lem:curve} hold at $y_0$; by that lemma this is so for general $y_0$. Nothing is assumed about the number of classes. Let $a,b$ be represented by $(d,s_a)$,
$(d,s_b)$ with the same ordered $d$. Consider matrices $U$ with
\begin{equation}\label{eq:intertwine}
 B_bU=UB_a,\qquad U\mapsto R_iUR_i^{-1}\ \text{ when }\ \sqrt{t+d_i}\mapsto-\sqrt{t+d_i}.
\end{equation}

\begin{lemma}\label{lem:delta}
The matrices $U$ in \eqref{eq:intertwine} that are regular, near $t=\infty$ in
the variable $x$, are the sections of a line bundle $\delta_{ab}$ on $X$, on
which $y$ acts as multiplication by $B_b$. Moreover
\[
 \delta_{ab}\otimes\delta_{bc}\cong\delta_{ac},\qquad
 \delta_{ab}\cong\delta_{ba},\qquad \delta_{ab}^{\otimes2}\cong\mathcal O_X .
\]
\end{lemma}
\begin{proof}
Away from $t=-d_i$ and $\infty$ the square roots are units. Let $A$ be the local
ring of power series in the base and $A'=A[y]/\chi$, a product of discrete
valuation rings by smoothness. The free module $A^8$, with $y$ acting by $B_a$, is torsion free
of generic rank one over $A'$, hence free of rank one. The same holds for $b$, so the intertwiners form
$\operatorname{Hom}_{A'}(A',A')=A'$. A generator is invertible over $A$, and its
transpose generates the intertwiners in the other direction because $B_a,B_b$ are symmetric.

Near $t=-d_i$ use $z=\sqrt{t+d_i}$. At $z=0$ the matrix $B_a$ has four double
eigenvalues. It is diagonalisable with nondegenerate eigenspaces, since the two dual blocks
have simple spectrum. After a cluster is split off, its $2\times2$ block is scalar at $z=0$. The
discriminant of the cluster has order one in $t$, so order two in $z$; hence the block minus the
scalar, divided by $z$, has distinct eigenvalues at $z=0$. So there are analytic normalised
eigenvectors. The two eigenvalues of the cluster are exchanged by $z\mapsto-z$; choose $w_a(z)$ for one and
$R_iw_a(-z)$ for the other, and the same for $b$. In these frames $U$ is diagonal and by
\eqref{eq:intertwine} the two entries of a cluster are $f(z),f(-z)$ with $f$ an arbitrary power series.
Here $z$ is the coordinate of $X$ at the point. On a circle around $t=\infty$ all seven square roots change sign. By
\eqref{eq:intertwine} this conjugates $U$ by $R_1\cdots R_7$. This product commutes with all $R_i$, since seven is odd, so it is a scalar. So $U$ is single valued near $t=\infty$, and it has an
expansion in $x$. Use there the frames of
Lemma~\ref{lem:infinity}: $U$ is diagonal with eight arbitrary entries regular in $x$. In every
case composition and transposition are multiplication and identity on the local entries.
\end{proof}

Put $\Theta_{ab}=L\otimes\delta_{ab}$, so $\Theta_{ab}^{\otimes2}\cong\omega_X$, and
\[
 p(a,b)=\dim H^0(X,\Theta_{ab})\bmod2 .
\]
An intertwiner regular at all finite $t$ has a unique expansion
\begin{equation}\label{eq:expansion}
 U=\sum_{|m|\ \mathrm{even}}f_m(t)\,\rho_mR_m,\qquad f_m\in\CC[t],
\end{equation}
because the $R_m$ with $|m|$ even are a basis of the $8\times8$ matrices, and the
coefficient of $R_m$ is odd in $\sqrt{t+d_i}$ exactly when $i\in m$.

\subsection{Independence of the signs}

The representative $s_b$ may be replaced by $\pm R_ms_b$, $|m|$ even. We must show that $p(a,b)$ does not
change. Put
\[
 A_m=\sum_{i\in m}Z_i-\tfrac{|m|}2D_\infty,\qquad\alpha_m=\mathcal O_X(A_m).
\]
The function $\prod_{i\in m}(t+d_i)$ has divisor $2A_m$. The matrix $\rho_mR_m$
intertwines $B$ and $R_mBR_m^{-1}$ and has divisor $A_m$ by the local description above. So the
replacement changes $\delta_{ab}$ to $\delta_{ab}\otimes\alpha_m$.

\begin{lemma}\label{lem:orthogonal}
$\delta_{ab}$ is orthogonal to every $\alpha_m$ for the Weil pairing on points of order two.
\end{lemma}
\begin{proof}
Choose a rational section $U$ of $\delta_{ab}$ without zeros or poles over infinity
and over the $-d_i$, with divisor $G$. Then $U^tU$ commutes with $B_a$ and is a function
$f$ on $X$ with divisor $2G$. Let $g=\det U$, a function on the line. Its divisor is the image
of $G$, and $f(D_\infty)=g(\infty)^2$. At $t=-d_i$ the matrix $U$ commutes with
$R_i$; let $P,Q$ be its blocks on the two dual eigenspaces. The block of $U^tU$
on the first is $Q^tP$, with eigenvalues the values of $f$ at the four points of $Z_i$.
So $f(Z_i)=\det P\det Q=g(-d_i)$. For $h=\prod_{i\in m}(t+d_i)$,
\[
 f(A_m)=\prod_{i\in m}g(-d_i)\cdot g(\infty)^{-|m|}=h(\operatorname{div}g)=h(G),
\]
where the middle equality is Weil reciprocity on the line. The quotient $f(A_m)/h(G)=1$ is the
Weil pairing of $\mathcal O(G)$ and $\alpha_m$.
\end{proof}

\begin{lemma}\label{lem:even}
For $|m|=0,2,4,6$ the dimension of $H^0(X,L\otimes\alpha_m)$ is $10,6,4,2$.
\end{lemma}
\begin{proof}
Let $n=|m|/2$ and $z=y+t^2$. Sections of $L(-A_m)\cong L\otimes\alpha_m$ are functions, regular
on the smooth affine curve, hence polynomials $f=\sum_{j\le7}f_j(t)z^j$, which vanish on $Z_i$ for $i\in m$, with poles of order
at most $3+n$ at the seven sheets other than $o$ and at most $6+n$ at $o$. On the seven sheets $z\sim-2d_it$, and
at $o$ one has $z\sim8t^2$. Let $\ell=\max(\deg f_j+j)$. If $\ell>3+n$, the leading form of degree $\ell$
vanishes at $(1,-2d_i)$ for all $i$. So it contains $z^7t^{\ell-7}$, which has at $o$ the
pole order $\ell+7$, larger than for all other terms; this is impossible. So $\ell\le3+n$.

If $n=0$, all ten monomials with $\deg f_j+j\le3$ are allowed. If $n=1$, the
bound $7$ at $o$ excludes $z^4$, of order eight, so $f$ has degree at most three in $z$. It
vanishes at four distinct values of $z$ for each $t=-d_i$, $i\in m$. So it is divisible by
$h=\prod_{i\in m}(t+d_i)$, and the quotient is an arbitrary polynomial with $\ell\le1+1=2$: dimension six.

Let $n=2$: $\ell\le5$, and the bound at $o$ is $8$. The orders of $z^5,tz^4,z^4$ are $10,9,8$, so $f$
has degree at most four with constant coefficient at $z^4$. Let $n=3$: $\ell\le6$, bound $9$.
The term $z^6$ has order $12$ and $tz^5$ order $11$; these exceed all others and are
excluded in turn. Then $az^5+(bt^2+ct+e)z^4$ remains, and the terms of order ten cancel only if $b=-8a$.
The quartic with roots $Z_i$ is the value at $t=-d_i$ of
\[
 z^4-4t^2z^3+P(t)z^2+\cdots,\qquad
 P(t)=6t^4-2\sum_TC_T^2\prod_{j\notin T}(t+d_j),
\]
as one sees by comparing its square with $\chi(t,z-t^2)$ and using
$\operatorname{tr}B=0$, $\operatorname{tr}B^2=8\sum C_T^2\rho_{T^c}^2$. Since
$\sum_TC_T^2=7$, the leading coefficient of $P$ is $-8$. At the six points
$t=-d_i$, $i\in m$, $f$ is the quartic times $az+(b+4a)t^2+ct+e$.
The coefficient of $z^3$ gives
$f_3(t)=aP(t)-4t^2((b+4a)t^2+ct+e)$ at these points. Both sides have degree at most
four, so they are equal. Now $\deg f_3\le3$, and the coefficient of $t^4$ gives $-8a-4(b+4a)=0$; with
$b=-8a$ we get $a=b=0$. Next $f_2=(ct+e)P$ at six points, where both sides have
degree at most five; $\deg f_2\le4$ gives $c=0$.

So for $n=2,3$ the coefficient of $z^4$ is a constant $e$. Every constant occurs: take
$f_3=-4et^2$, for $n=3$ also $f_2=eP$, and interpolate the other $f_j$ at the $2n$
points; the degrees $2n-1\le3+n-j$ for $n=2$, $j\le2$, and for $n=3$, $j\le1$, are allowed. If $e=0$,
then $f$ is divisible by $h$, with a quotient satisfying $\ell\le3-n$. The dimensions are
$1+3$ and $1+1$.
\end{proof}

\begin{proposition}\label{prop:sign}
$p(a,b)$ depends only on the unordered pair of classes. Let $a(\tau),b(\tau)$ be two analytic branches of classes over the
same path in $\CC^{13}$. If at every point of the path the spectrum is simple and the conclusions of Lemma~\ref{lem:curve} hold,
then $p(a(\tau),b(\tau))$ is constant.
\end{proposition}
\begin{proof}
By Riemann and Mumford \cite{MumfordTheta}, $\delta\mapsto h^0(L\otimes\delta)+h^0(L)$ modulo two is a
quadratic form on the points of order two, with the Weil pairing as polar form. It vanishes on
$\alpha_m$ by Lemma~\ref{lem:even}, and $\delta_{ab}\perp\alpha_m$. So replacing $\delta_{ab}$ by
$\delta_{ab}\otimes\alpha_m$ does not change the parity. A change of the order of the axes is a signed permutation, made
proper by a sign; a common spin lift conjugates $B_a$, $B_b$ and $U$. Symmetry is in
Lemma~\ref{lem:delta}. Along the path the representatives $(d,s_a)$ and $(d,s_b)$ can be continued analytically. The curves $X$ and the local frames in the proof of
Lemma~\ref{lem:delta} vary analytically. So $\Theta_{ab}$ is an analytic family of theta
characteristics, and its parity is constant \cite{Atiyah,MumfordTheta}.
\end{proof}

\subsection{Computing a parity}

An approximate computation cannot show that a dimension is two and not zero. The following
device needs only linear systems without nonzero solution.

\begin{lemma}\label{lem:switch}
Let $E$ be a sum of $k$ distinct points at infinity other than $o$. Write a section of $\Theta_{ab}(E)$ at
the point $i\in E$, in the frames of Lemma~\ref{lem:infinity}, as $u_it^4+v_it^3+\dots$, let
$\partial_y\chi=c_it^8(1+\beta_i/t+\dots)$ on this sheet, and put $w_i=v_i-\frac12\beta_iu_i$. If
no nonzero section of $\Theta_{ab}(E)$ has $w_i=0$ for all $i\in E$, then
$h^0(\Theta_{ab})\equiv k\pmod2$.
\end{lemma}
\begin{proof}
A section of $\Theta_{ab}(-E)$ has $u=v=0$, so $H^0(\Theta_{ab}(-E))=0$. Riemann--Roch, with $\Theta_{ab}^2\cong\omega_X$,
gives $h^0(\Theta_{ab}(E))=k$. So $w$ is a system of coordinates, and $u=Aw$ for a matrix $A$. For two sections
$\sigma,\sigma'$ the differential $\sigma\sigma'dt/\partial_y\chi$ has poles only on $E$, with residue
$-c_i^{-1}(u_iw_i'+u_i'w_i)$ at $i$. The sum of the residues is zero, so
$\operatorname{diag}(c_i^{-1})A$ is skew, and has even rank. Its kernel is the space of sections with $u=0$, which is
$H^0(\Theta_{ab})$.
\end{proof}

By \eqref{eq:expansion} the sections in Lemma~\ref{lem:switch} with $w=0$ are
the solutions of a linear system in the coefficients of the $f_m$,
$\deg f_m\le6-|m|/2$, of which there are $7+21\cdot6+35\cdot5+7\cdot4=336$. The
equations are $B_bU=UB_a$; the vanishing of the terms $t^6$ and $t^5$ on the
seven sheets; the vanishing of $u_i$ for $i\notin E$; and $w_i=0$ for $i\in E$. The pole of order six at
$o$ is allowed.

\begin{calculation}\label{calc:parity}
Over the target of the witness, for the $136$ classes of Section~\ref{sec:witness} numbered
as in \texttt{data/seeds.txt}, let $x_i\in\mathbf F_2^8$ be the vectors listed in
\texttt{data/labels.txt}, translated by \texttt{fe}. For all $9180$ pairs $i<j$ there is a divisor
$E$ with $k\equiv[x_i,x_j]$ for which the linear system has only the zero solution.
\end{calculation}
The program \texttt{parity.py} encloses the roots, expands the frames in balls, and multiplies
the $336$-column matrix by an approximate left inverse. The product differs from the identity by less than $1/2$ in
the row-sum norm, all rounding errors included. For $8709$ pairs the last step is done in double precision with an a priori bound for the
rounding error of every entry, and for the other $471$ pairs in ball arithmetic. So the columns are independent. This is a proof for the exact classes;
no number is assumed to be zero because it is small.

\subsection{The finite geometry}\label{sec:finite}

Write elements of $\mathbf F_2^8$ as $x=(\alpha,\beta)$ with $\alpha,\beta\in\mathbf F_2^4$, and put
\[
 [x,x']=\alpha\cdot\beta'+\beta\cdot\alpha',\qquad q(x)=\alpha\cdot\beta,\qquad
 o=\mathtt{fe},\qquad Q(x)=q(x)+[x,o].
\]
In hexadecimal notation the first digit is $\alpha$. We have $q(o)=1$ and $Q(x)=q(x+o)+1$. So
$\mathcal X=\{x:Q(x)=1\}$ is the translate by $o$ of the $136$ zeros of
$q$. The quadratic form $Q$ has $120$ zeros, hence is of minus type. Put
\[
 Y_{xx'}=(-1)^{[x,x']}\qquad(x,x'\in\mathcal X).
\]

\begin{lemma}\label{lem:Y}
Each row of $Y$ has $64$ entries $+1$ (one on the diagonal) and $72$ entries
$-1$. Moreover $Y^2=128I+8Y$; the eigenvalues of $Y$ are $16$ and $-8$, with
multiplicities $51$ and $85$. If $x,x'\in\mathcal X$ and $[x,x']=1$, then
$x+x'\in\mathcal X$. A permutation of $\mathcal X$ that preserves $Y$ is the restriction of a
unique element of $O(Q)=O_8^-(2)$.
\end{lemma}
\begin{proof}
Since $\sum_z(-1)^{Q(z)}=120-136=-16$ and $Q(z)+[z,v]=Q(z+v)+Q(v)$,
\[
 \sum_{z\in\mathcal X}(-1)^{[z,v]}
 =\tfrac12\sum_z\bigl(1-(-1)^{Q(z)}\bigr)(-1)^{[z,v]}=128\,\delta_{v,0}+8(-1)^{Q(v)}.
\]
For $v=x\in\mathcal X$ this is the row sum $-8$. For $v=x+x'$ we have $Q(v)=[x,x']$, which gives $Y^2$.
The trace $136$ gives the multiplicities, and $Q(x+x')=1+1+[x,x']$ the next claim. The set $\mathcal X$ has more than
$128$ elements, so it spans, and the form is nondegenerate. So a permutation that preserves the
form on $\mathcal X$ preserves linear relations and extends to a linear isometry $g$ of $[\,,]$.
The function $Q\circ g-Q$ is linear and vanishes on $\mathcal X$.
\end{proof}

\begin{theorem}\label{thm:labels}
Over every point of a dense open set $O\subset\CC^{13}$ there are exactly
$136$ classes, and there is a bijection $i\mapsto x_i$ of the classes with $\mathcal X$ such that
$p(i,j)=[x_i,x_j]$ for $i\ne j$. It is unique up to $O_8^-(2)$. The monodromy group of the classes
is contained in $O_8^-(2)$.
\end{theorem}
\begin{proof}
Let $O$ be the set of points with simple spectrum and exactly $136$ classes, all with $J\ne0$, where the conclusions of
Lemma~\ref{lem:curve} hold. Near a point of $O$ the classes are $136$ analytic branches, and Proposition~\ref{prop:sign} applies to each pair. The set contains a dense open set by
Theorem~\ref{thm:degree} and Lemma~\ref{lem:curve}, and the target of
the witness has all the properties; shrink $O$ to a Zariski open set containing it. This is connected. Continue the
bijection of Calculation~\ref{calc:parity} along paths. The rest is Lemma~\ref{lem:Y}.
\end{proof}

From now on we write $i\in\mathcal X$ for the classes, $Y_{ij}=\pm1$, and call a pair $i\ne j$
\emph{positive} or \emph{negative} by the sign of $Y_{ij}$. For a negative pair $i+j$ denotes the third class
with $x_{i+j}=x_i+x_j$. It forms negative pairs with $i$ and $j$.
\section{The monodromy group}\label{sec:monodromy}

\begin{theorem}\label{thm:monodromy}
The monodromy group of the $136$ classes is the full orthogonal group $O_8^-(2)$ of the quadratic form $Q$, acting
on $\mathcal X=\{Q=1\}$. This remains true after the eigenvalues of $D$ have been ordered.
\end{theorem}

\subsection{The critical hypersurface}

Let $L_1,\dots,L_{14}$ be a basis of the Lie algebra of $G_2$, acting on $\operatorname{Sym}_0$ by
$D\mapsto[L_a,D]$, and let $\mathrm{vol}$ be the constant volume form on $\operatorname{Sym}_0$. Put
\[
 \Theta_D(U_1,\dots,U_{13})=\mathrm{vol}\bigl([L_1,D],\dots,[L_{14},D],U_1,\dots,U_{13}\bigr).
\]

\begin{lemma}\label{lem:ramification}
There is a homogeneous polynomial $\mathcal J\in R$ of degree $42$ with
\[
 dp_2\wedge\dots\wedge dH_*=\mathcal J\,\Theta .
\]
It is irreducible. On matrices with simple spectrum $F$ is submersive exactly where $\mathcal J\ne0$, and $\mathcal J$
is a constant multiple of $J$.
\end{lemma}
\begin{proof}
If $D$ has a cyclic vector, the fourteen vectors $[L_a,D]$ are independent: a matrix that commutes with $D$ is then a
polynomial in $D$, hence symmetric, while a combination of the $L_a$ is skew. If $D$ has no cyclic vector,
some $D-\lambda$ has rank at most five. Symmetric $7\times7$ matrices of rank at most five have codimension three, so
such $D$ have codimension at least two. So the coefficients of
$\Theta$ have no common factor. At a general point both sides are alternating $13$-forms that vanish when one argument is tangent to the
orbit; they are proportional, with a rational factor $\mathcal J$, which is a polynomial since the
coefficients of $\Theta$ have no common factor. Its degree is $(69-13)-14=42$. It is $G_2$-invariant. On simple spectrum
$\Theta\ne0$, which gives the statement on $F$. There $J$ and $\mathcal J$ are two Jacobians for the same map, with
respect to invariant volumes on the space of orbits. The two volumes are proportional by a constant:
$\mathrm{vol}$ is $\prod(d_i-d_j)\,\mathrm{vol}_d$ times the invariant volume on frames, and contraction with the orbit
directions leaves $\mu$.

Irreducibility is a calculation on lines. Suppose $\mathcal J$ is a product of forms of positive degrees over $\QQ$. After scaling it is a
product of primitive integral forms (Gauss), and for a prime $p$ not dividing its
content the reduction factors with the same degrees, if the reduction has degree $42$. The program \texttt{rank\_divisor.py} restricts $\mathcal J$ modulo a prime to random lines
$D=A+\tau B$ on which the degree in $\tau$ is $42$. For two primes it finds lines whose irreducible factors have degrees such that no number other
than $0$ and $42$ is a sum of some of the degrees on every line. So $\mathcal J$ is irreducible modulo $p$, hence over
$\QQ$. On one line there is a simple root over the field with $p$ elements. If $\mathcal J$ became reducible
over $\overline\QQ$, then it would be a norm, and modulo $p$ the irreducible form would be a product of conjugate forms over an
extension of the field with $p$ elements. A rational zero would be a zero of all conjugates and therefore singular. But a
simple root on a line is a smooth point.
\end{proof}

In the last step we used that an irreducible form over a finite field that is not absolutely irreducible is, up to a constant, the
product of its conjugates; and that a form which is absolutely irreducible modulo $p$ is absolutely irreducible in
characteristic zero.

\subsection{One ordinary fold}

\begin{proposition}\label{prop:fold}
There is an exact point of $\CC^{13}$, with simple spectrum, over which there are one class where $F$ has an ordinary fold
and at least $43$ further distinct classes where $F$ is submersive. Consequently:
\begin{enumerate}
\item the closure $B$ of $F(\{\mathcal J=0\})$ is an irreducible hypersurface, and $F$ has an ordinary fold at the
general point of $\mathcal J=0$;
\item a small loop around a general point of $B$ acts on the classes as a nontrivial permutation that fixes at least $43$ of them.
\end{enumerate}
\end{proposition}
\begin{proof}
Use the map $f$ of Section~\ref{sec:witness} for $d=(0,1,\dots,6)$ with the index of the eigenvalue $0$ in the place
of $3$. (The observations and $f$ for translated eigenvalues are equivalent by the shift formula \eqref{eq:shift}.)
Let $P(s)=\det f'(s)$. The file \texttt{data/fold.txt} gives a rational point $y$ on the sphere $s^ts=172$, and
\texttt{fold.py} verifies the following in exact arithmetic.

\emph{A critical point.} The point $y$ is the image of an integer vector $s_0$ under a reflection whose vector has one free rational entry.
When this entry changes by $\pm10^{-432}$, $P$ has opposite signs. So there is an exact real point $s_*$ with $P(s_*)=0$ at distance less
than $10^{-430}$ from $y$.

\emph{It is a fold.} Let $v_0(s)$ be the first column of $\operatorname{adj}f'(s)$ and $\mathcal R(s)=dP_s[v_0(s)]$. At the centre, rounded
to multiples of $10^{-365}$, the program finds $|\mathcal R|>10^{-10}$. The derivative is obtained from
values of $P$ at nine points by the difference formula that is exact for polynomials of degree eight; each entry of $f'$ has degree at most seven. The sums of the absolute values
of the coefficients are less than $8\cdot10^{14}$ for an entry of $f'$, hence less than $10^{125}$ for $P$ (of degree $\le26$),
$10^{110}$ for a cofactor and $10^{239}$ for $\mathcal R$ (of degree $\le50$). On vectors with entries at most $15$ the function
$\mathcal R$ has Lipschitz constant less than $10^{305}$. So $\mathcal R(s_*)\ne0$. Therefore $f'(s_*)$ has rank seven, $v_0(s_*)$ spans
its kernel, and $P$ has nonzero derivative along the kernel. This is an ordinary fold: take seven independent outputs as coordinates;
the eighth is then a function with a nondegenerate critical point on the remaining line. The entry $s^ts$ is among the
outputs, and the eigenvalues may be added as further coordinates on both sides, so the statement holds for $F$ near this class. All $35$ numbers $C_T(s_*)$ are
nonzero, so no sign change of the axes other than the identity fixes the class: a sign vector $\epsilon$ with $\epsilon_i\epsilon_j\epsilon_k=1$ for
all triples is constant, and equal to one. Hence the fold is not changed by the quotient.

\emph{Other classes.} For $43$ further approximate solutions the contraction test of Proposition~\ref{prop:lower} is carried
out at the target $f(y)$, with residual less than $10^{-69}$; the change to $f(s_*)$ is less than $10^{-390}$. The
squares $C_T^2$ separate the $43$ solutions from each other and from $s_*$ by more than $1/100$.

(i) $\mathcal J=0$ is irreducible, so its points with simple spectrum and a fold form a dense open subset. The image has dimension at
most $12$, since the fibres contain $14$-dimensional orbits and $26-14=12$, and at a fold the image of the critical hypersurface has dimension $12$.

(ii) The sheets that are regular at the point found, and the two sheets of the fold, continue to all
nearby points of $B$. Take a general such point and a small disk transverse to $B$, so that the loop lies in the set where the
classes form a covering. The $43$ classes are single valued on the disk and the two sheets of the fold are exchanged.
Loops around general points of the irreducible hypersurface $B$ are conjugate.
\end{proof}

\subsection{Transvections}

\begin{proof}[Proof of Theorem~\ref{thm:monodromy}]
By Theorem~\ref{thm:labels} the group $G$ is contained in $O(Q)$. It is transitive, because the source, the space of pairs of an
ordered spectrum and a spinor with $N\ne0$, is irreducible.

Let $g\in G$ be the permutation of Proposition~\ref{prop:fold}(ii). We claim that a subspace $U\subset\mathbf F_2^8$ of dimension
six contains at most $40$ vectors with $Q=1$. The radical $U_0$ of $[\,,]$ on $U$ has dimension zero or two (it is $U^\perp\cap U$). If $Q\ne0$
on $U_0$, where $Q$ is linear, then $32$ vectors have $Q=1$. Otherwise $\bigl(\sum_U(-1)^Q\bigr)^2=|U|\cdot|U_0|\le2^8$, as one sees by expanding the
square, and the number is at most $32+8$. The fixed vectors of $g$ form a subspace containing at least
$43$ vectors with $Q=1$, and $g\ne1$. So they form a hyperplane $a^\perp$. Then $gx-x$ is orthogonal to all fixed vectors, so it is a multiple of $a$, and
$g(x)=x+[x,a]a$; invariance of $Q$ gives $Q(a)=1$. This is the \emph{transvection} $t_a$. Since $G$ is transitive
on $\mathcal X$, it contains $t_a$ for all $a\in\mathcal X$.

It remains to see that the $t_a$ generate $O(Q)$. As $G$ is transitive, it is enough that $G$ contains the stabiliser of
one $a$. This stabiliser acts on the symplectic space $a^\perp/\langle a\rangle$ of dimension six. Each of its nonzero elements has exactly one
representative $x\in a^\perp$ with $Q(x)=1$, because $Q(x+a)=Q(x)+1$. So $G$ induces all symplectic transvections, and these generate
$\operatorname{Sp}_6(2)$: two vectors with $[x,y]=1$ are exchanged by $t_{x+y}$, two orthogonal ones are connected through a vector that is not orthogonal
to either, and the same steps inside $e^\perp$ move any $f$ with $[e,f]=1$ to any other $f'$ with $[e,f']=1$ (if $[f,f']=1$ then $f+f'\in e^\perp$; if $[f,f']=0$ and
$f\neq f'$, pass through $f+e$). Then use induction on $\langle e,f\rangle^\perp$. An isometry that acts trivially on
$a^\perp/\langle a\rangle$ and fixes $a$ fixes the representatives with $Q=1$, hence fixes $a^\perp$ pointwise. So it is $1$ or $t_a$.
\end{proof}

The transvection $t_a$ fixes the $x\in\mathcal X$ with $[x,a]=0$. By Lemma~\ref{lem:Y} there are $64$ of these, among them $a$, and the
other $72$ are exchanged in $36$ pairs $\{x,x+a\}$. By Proposition~\ref{prop:fold} and conjugation, the loop
around a general point of $B$ is of this kind.
\begin{corollary}\label{cor:folds}
Over a general point of $B$ the $36$ pairs of moving classes merge in $36$ ordinary folds, or escape.
\end{corollary}
\begin{proof}
A class that does not escape over this point, and is not critical, is fixed. At a critical point over a general point of $B$ the map has an
ordinary fold by Proposition~\ref{prop:fold}(i).
\end{proof}
\section{A module of rank fifteen}\label{sec:module}

For $a,b\ge0$ put, in an orthonormal eigenframe with $N=1$,
\[
 G_{ab}=\sum_{i,j,k}d_i^ad_j^bd_k\,C_{ijk}^2,\qquad g=G_{23},\qquad
 W_{i_1\dots i_r}=\operatorname{tr}(KD^{i_1}KD^{i_2}\cdots KD^{i_r}).
\]
These are elements of $R$, of weight $a+b+1$ and $2r+i_1+\dots+i_r$. Let $z=(z_1,\dots,z_{14})$ be the column with the following entries and
weights $w_1,\dots,w_{14}$, whose sum is $147$.
\begin{center}\small\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{l|cccccccccccccc}
\toprule
$z_j$&$W_{02}$&$W_{03}$&$W_{04}$&$W_{05}$&$W_{23}$&$W_{06}$&$W_{24}$&$W_{16}$&$W_{25}$&$W_{015}$&$vW_{16}$&$W_{36}$&$vW_{36}$&$v^2W_{36}$\\
$w_j$&$6$&$7$&$8$&$9$&$9$&$10$&$10$&$11$&$11$&$12$&$12$&$13$&$14$&$15$\\
\bottomrule
\end{tabular}
\end{center}
Put $c_v=0$ and $c_u=-91p_2$. Lemma~\ref{lem:J} says $XJ=2c_XJ$ for $X=v,u$. In this section and later, $X$ stands for either of the fields $v,u$.

\begin{theorem}\label{thm:module}
\begin{enumerate}
\item $M=S+\sum_jSz_j$ is a free $S$-module of rank $15$ and is preserved by $v$ and $u$. It contains $G_{ab}$ for
$0\le a,b\le6$, and it is generated by $1$ and $g$ under the operations of $S$, $v$ and $u$.
\item There are a column $C\in S^{14}$, with $C_j$ homogeneous of weight $w_j$, and matrices $A_v$, $A_u$ over $S$, such that $Z=z-C$
satisfies $XZ=A_XZ$.
\item There is a nondegenerate alternating $14\times14$ matrix $\Omega$ over $S$ whose entries
$\Omega_{ij}$ have weight $21-w_i-w_j$, with
\begin{equation}\label{eq:omega}
 X\Omega=c_X\Omega-\Omega A_X-A_X^t\Omega .
\end{equation}
It is unique up to a constant factor. We normalise it by
$\Omega_{1,14}=-1$, the entry for the pair $W_{02},v^2W_{36}$.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:lift}
There is $F\in R_{21}$ with $F\notin S$ and $XF=c_XF$. The kernel of $v$ on $R_{21}$ is $\CC F$. On the chart of Lemma~\ref{lem:C}
the function $F$ has a simple pole along the divisor of null spinors.
\end{theorem}

The explicit data $A_X,C,\Omega,F$ are in the files \texttt{rules.json}, \texttt{relation.txt}, \texttt{lift.txt} and \texttt{relation\_shift.txt}.
The last two fix the scale of $F$. The proof is by exact calculation, as follows.

\begin{calculation}\label{calc:module}
(\texttt{module.py}) The program fixes $3343$ integral matrices in $\operatorname{Sym}_0$.
The Hilbert series of $R$ gives $\dim R_{21}=1839$, $\dim R_{22}=2491$, $\dim R_{23}=3342$. Values of products of explicit invariants
at these matrices form matrices of rank $2491$ in weight $22$ and $3342$ in weight $23$ modulo a prime. The rational
rank is at least this large. So these products span $R_{22}$ and $R_{23}$, and \emph{an invariant of weight $22$ or $23$ that vanishes at
the $3343$ matrices is zero}. The same holds in smaller weights, by multiplication with a suitable
product of $p_2$ and $p_3$. Hence an identity between invariants of weight at most $23$ is proved by comparing integers.
This proves the formulas for $v$ and $u$ on the observations (Calculation~\ref{calc:descent}) and on the $z_j$, and the expressions of the $G_{ab}$ in $M$.
\end{calculation}

\begin{proof}[Proof of Theorem~\ref{thm:module}]
(i) Closure and $G_{ab}\in M$ are Calculation~\ref{calc:module}. At the $136$ classes of the witness (Section~\ref{sec:witness}) the
$136\times15$ matrix of values of $1,z_1,\dots,z_{14}$ has rank $15$: this is part of Calculation~\ref{calc:trace} below. So
$1,z_1,\dots,z_{14}$ are linearly independent over $\operatorname{Frac}S$. For generation, consider the constant
coefficients in the expressions of $vz_j$ and $uz_j$. In each weight above six, the constant
coefficient vectors coming from lower weight span all $z_j$ of that weight. By induction on the weight
all $z_j$ are obtained from $z_1$ and $1$. Finally $g\in M_6=S_6+\CC z_1$, and the coefficient of $z_1$ is not zero.

(ii) Write $Xz=A_Xz+b_X$. The program \texttt{forms.py} reads $C$ from \texttt{relation.txt} and verifies $XC=A_XC+b_X$ for both fields.

(iii) The entries of $\Omega$ of weight zero are constants. Equation \eqref{eq:omega} for these constants has a one-dimensional
space of solutions. The program \texttt{forms.py} extends a solution weight by weight and verifies \eqref{eq:omega} for both fields in
$\QQ[p_2,\dots,q_6,H_*]$. The determinant of $\Omega$ has weight $14\cdot21-2\cdot147=0$, so it
is the determinant of the constant part, which is not zero. Uniqueness is part of Calculation~\ref{calc:gram}: the equation satisfied by
$\Omega^{-1}$ has a one-dimensional space of solutions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lift}]
The file \texttt{lift.txt} contains an element $f\in R_{21}$ as a polynomial in the observations, the $W$'s and the contractions
$\sum d_i^ad_j^bd_k^cC_{ijk}^2$. By Calculation~\ref{calc:module}, $vf\in S$ and $uf+91p_2f\in S$. The element
$G\in S_{21}$ of \texttt{relation\_shift.txt} satisfies $XG=c_XG+(Xf-c_Xf)$, a polynomial identity. So $F=f-G$ satisfies $XF=c_XF$. The values at the
$3343$ matrices show $f\notin S$.

Now consider $v\colon R_{21}/S_{21}\to R_{22}/S_{22}$. The dimensions are $1839-837$ and $2491-1074$, and $vR_{21}+S_{22}$ has
dimension at least $2075$ (a rank modulo a prime). So the image has dimension at least $1001$ and the kernel dimension at most one. Since $v$ is injective on $S_{21}$ (rank $837$), the
kernel of $v$ on $R_{21}$ has dimension at most one, and it contains $F$.

For the pole, use the coordinates $(y,\tau)$ of Lemma~\ref{lem:C}, with $y=(b,c,d,e,f,g,t_2,\dots,t_7)$ of weights
$(1,2,3,3,4,5,2,\dots,7)$; the function $\tau$ has weight $-6$, by the diagonal torus of the chart. The fields preserve $\tau=0$, because it is mapped onto $C$ and $F$ is \'etale along it at a general
point; here we use that $C$ is preserved, by Lemma~\ref{lem:everyescape}. Write $X\tau=a_X\tau$ and let
$\overline X$ be the restriction of $X$ to $\tau=0$. If $F$ has a pole of order $m\ge1$, then its leading coefficient $\varphi$ is a polynomial in $y$
of weight $21-6m$, since in this chart all invariants are polynomials in $y$ and $\tau$ divided by powers of $\rho=2\tau(1+\cdots)$, and
\begin{equation}\label{eq:symbol}
 (\overline X-m\,a_X)\varphi=c_X\varphi .
\end{equation}
So $m\le3$. The program \texttt{poles.py} computes $\overline X$ and $a_X$ modulo a prime at $1750$ points and finds that
\eqref{eq:symbol} has no nonzero solution for $m=2$ ($137$ unknown coefficients) and $m=3$ ($6$ coefficients). A solution in characteristic zero,
scaled to be primitive, would give one modulo the prime. So $F$ has at most a simple pole. It has a pole: at six points modulo the prime, its
coefficient at $\tau^{-1}$ is not zero.
\end{proof}

\begin{remark}
The proof of Lemma~\ref{lem:everyescape} uses only Theorem~\ref{thm:module} and Lemmas~\ref{lem:somepole} and~\ref{lem:semi}; so there is no circle. In the next
section the pole of $F$ is used only through the fact that $F$ has \emph{some} pole over $C$.
\end{remark}

\subsection{Every escape is visible in the module}

\begin{lemma}\label{lem:somepole}
Consider a one-parameter family of classes over the field of Laurent series in $\epsilon$, whose observations are power series in $\epsilon$ and whose eigenvalues stay distinct
at $\epsilon=0$. If the projective spinor tends to a null spinor, then some $G_{ab}$ with $0\le a,b\le6$ has a pole.
\end{lemma}
\begin{proof}
Use an eigenframe and a spinor $s(\epsilon)$ that is regular and not zero at $\epsilon=0$. Then $C_{ijk}=C_{ijk}(s)/N(s)$.
Put $\widehat A_{ij}=\sum_kd_kC_{ijk}(s)^2$, so $G_{ab}=N^{-2}\sum_{i,j}d_i^ad_j^b\widehat A_{ij}$. Suppose that no $G_{ab}$ has a
pole. Inverting two Vandermonde matrices we see that $\widehat A_{ij}/N^2$ is regular. So all $\widehat A_{ij}$ vanish at $\epsilon=0$.

\emph{The centre.} Let $W$ be the isotropic three-plane of $s(0)$, with a basis whose $i$th coordinates form $w_i\in\CC^3$. After scaling,
$C_{ijk}(s(0))=\det(w_i,w_j,w_k)$. Let $\Sigma=\sum_kd_kw_kw_k^t$, the restriction of the form $D$ to $W$. At the centre
\[
 \widehat A_{ij}=(w_i\times w_j)^t\Sigma(w_i\times w_j)=0,\qquad
 0=\tfrac12\sum_jd_j\widehat A_{ij}=w_i^t\operatorname{adj}(\Sigma)w_i .
\]
Multiply the second equation by $d_i$ and sum; the result is $0=\operatorname{tr}(\operatorname{adj}(\Sigma)\Sigma)=3\det\Sigma$. If $\Sigma$ had rank two,
$\operatorname{adj}\Sigma=\pm\ell\ell^t$ with $\ell\ne0$ and $\ell\cdot w_i=0$ for all $i$; but the $w_i$ span $\CC^3$. If $\Sigma=\ell\ell^t$, then
$\ell\cdot(w_i\times w_j)=0$ for all $i,j$, and the products span $\CC^3$. So $\Sigma=0$, that is, $DW\subset W^\perp$.

A $D$-invariant subspace is a coordinate subspace, so it is not isotropic unless it is zero. Since $\dim W^\perp/W=1$, the space $W_1=\{x\in W:Dx\in W\}$ has
dimension two. In the same way there is $x\ne0$ in $W_1$ with $Dx\in W_1$. Then $x,Dx,D^2x$ lie in $W$ and are independent, so they span $W$, and
$x^tD^jx=0$ for $0\le j\le5$. This means $\sum_id_i^jx_i^2=0$ for these $j$, so $x_i^2$ is a constant times $\prod_{k\ne i}(d_i-d_k)^{-1}$. Therefore
\emph{for a given ordered spectrum the plane $W$ is unique up to sign changes of the axes}.

\emph{The normal form.} The matrices $D(t)=A+\sum_{j\ge2}t_j(A^t)^{j-1}$ of Section~\ref{sec:degree}, symmetric for the antidiagonal form, realise each spectrum with sum zero. The plane
$\langle e_5,e_6,e_7\rangle$ is isotropic, and $D(t)$ maps it into its orthogonal space $\langle e_4,\dots,e_7\rangle$. By the uniqueness it is the
plane found above, up to a symmetry commuting with $D$. Eigenframes depend analytically on $\epsilon$. So we can change the
frame analytically such that $D=D(t(\epsilon))$ and $s=(y_1,\dots,y_7,1)$, where the last coordinate is $h$ of
Section~\ref{sec:degree} and $y_1,\dots,y_7$ are small. Let $m\geq1$ be the minimum of their orders. $N$ vanishes at $y=0$, so its order is at least $m$.

The numbers $N^2G_{ab}$ are polynomials of degree four in $s$ which vanish at $y=0$, by the first part. Let $\lambda_{ab}(y;t)$ be their linear parts in $y$. The
program \texttt{null.py} shows that for $t=0$ the linear forms $\lambda_{ab}(y;0)$ have rank seven. The torus of the chart gives the coordinates
$y$ weights $-3,-2,-1,0,0,1,2$ and the coefficient $t_j$ weight $j$, and $\lambda_{ab}$ has weight $a+b+1-9$ in $(y,t)$. Choose seven of the forms that are independent at $t=0$, and order them by
weight. Their matrix is block triangular, with the matrix at $t=0$ as its block diagonal part. So they are independent for all $t$. Consequently some $N^2G_{ab}$ has order exactly $m$, and
$G_{ab}$ has order at most $m-2m<0$, a contradiction.
\end{proof}
\section{The branch divisor and its one escaping class}\label{sec:branch}

Let $B$ be the closure in $\CC^{13}$ of the image of the irreducible critical
hypersurface $\{\mathcal J=0\}$ (Lemma~\ref{lem:ramification}). By
Proposition~\ref{prop:fold} it is an irreducible hypersurface. Let $b$ be its
reduced equation and $\beta$ the weight of $b$. A small loop around a general
point of $B$ acts on the labels by a transvection
$x\mapsto x+[x,v_0]v_0$ with $Q(v_0)=1$; we call $v_0$ the \emph{direction} of
the loop. It exchanges $36$ pairs of labels and fixes $64$, among them $v_0$.

\begin{theorem}\label{thm:branch}
The weight of $b$ is $168$. Over a general point of $B$ the $72$ moving labels
merge in $36$ ordinary folds, the $63$ fixed labels other than $v_0$ are
regular classes, and the class labelled $v_0$ escapes: its projective spinor
becomes null. There $1/J_{v_0}$ vanishes to order exactly two and $g=G_{23}$
has a simple pole. Over every other prime divisor of $\CC^{13}$ the functions
$g_i$ have no pole and the $J_i$ have neither zero nor pole; no class escapes there if the spectrum is
generically simple.
\end{theorem}

The proof counts weights. Throughout, a prime divisor $E$ of the target carries
a valuation normalised by a local equation of $E$, extended to a normal closure
of the labelled field.

\subsection{Weights of invariant divisors}

Call a nonzero homogeneous polynomial $f$ \emph{semi-invariant} if $vf=0$ and
$uf=c\,p_2f$ with $c$ constant. We use the term both for $f\in S$ and for
$f\in R$.

\begin{lemma}\label{lem:semi}
Let $f\in S$ or $f\in R$ be homogeneous, and suppose $f$ divides $vf$ and $uf$.
Then $f$ is semi-invariant, every factor of $f$ is semi-invariant, and the
weight of $f$ is divisible by $21$.
\end{lemma}
\begin{proof}
The quotient $vf/f$ has weight one and $uf/f$ has weight two. Since $R_1=0$ and
$R_2=\CC p_2$, $f$ is semi-invariant. A derivation that preserves the ideal of
$f$ preserves the ideal of each irreducible factor, by the product rule, so the
second claim follows from the first. For the weight, pull $f$ back to $R$ if
necessary and use the chart $(d,x)$ around the Fano diagonal. Let $n$ be the
weight of $f$ and let $c_a(d)x^a$ be a nonzero monomial in its lowest-degree
part in $x$. By Lemma~\ref{lem:diagonal} the linearised fields act on each such
monomial separately. There
\[
 V\log P_L=-2\sum_{i\in L}d_i,\qquad
 V\Bigl(x_i^2D_i^2P\prod_{L\ni i}P_L^{-3}\Bigr)=
 U\Bigl(x_i^2D_i^2P\prod_{L\ni i}P_L^{-3}\Bigr)=0,
\]
so $c_a=C\,P^{k}\prod_i\bigl(D_i^{2}P\prod_{L\ni i}P_L^{-3}\bigr)^{a_i/2}$
with $k=n/21$ and $C$ constant: the quotient of the two sides has weight zero,
is killed by $V$, and has $U$-logarithmic derivative a constant times $p_2$, so
it is constant by the last part of Lemma~\ref{lem:diagonal}. The seven cubics
$P_L$ are irreducible, pairwise non-proportional, and not proportional to a
factor of any $D_i$. The exponent of $P_L$ in the polynomial $c_a$ is
$k+\frac12\sum_ia_i-\frac32\sum_{i\in L}a_i$, and it must be an integer. Hence
$2k$ is an integer. As $21k=n$ is an integer, so is $k$.
\end{proof}

\begin{lemma}\label{lem:variables}
Let $e\in S$ be a nonconstant semi-invariant. Then at least one of
$\partial e/\partial q_4$, $\partial e/\partial q_6$, $\partial e/\partial H_*$ is
not zero.
\end{lemma}
\begin{proof}
Suppose $e$ is a polynomial in $p_2,\dots,p_7,q_1,q_2,q_3,q_5$. In each step we
compare the coefficients of a variable that does not occur in $e$ on the two sides of $ve=0$ and $ue=c\,p_2e$.
The rules of Calculation~\ref{calc:descent} that contain the variable in question have
the following terms in it.
\begin{center}\small
\begin{tabular}{ll}
\toprule
variable & terms\\
\midrule
$H_*$ & $uq_5\ni-28H_*$\\
$q_6$ & $vp_7\ni98q_6$;\quad $up_6\ni84q_6$\\
$q_4,q_5$ & $vp_5\ni70q_4,\ vq_3\ni126q_4$;\quad $up_5\ni70q_5,\ uq_3\ni-56q_5$\\
$q_3,q_4$ & $vp_4\ni56q_3,\ vq_2\ni-28q_3$;\quad $up_4\ni56q_4,\ uq_2\ni14q_4$\\
$q_2,q_3$ & $vp_3\ni42q_2,\ vq_1\ni378q_2$;\quad $up_3\ni42q_3,\ uq_1\ni-84q_3$\\
\bottomrule
\end{tabular}
\end{center}
The first line gives $\partial e/\partial q_5=0$. Then $q_6$ occurs only in
$vp_7$, so $\partial e/\partial p_7=0$, and after that in $ue$ only through $up_6$, so
$\partial e/\partial p_6=0$. The third line now gives two independent linear
relations between $\partial e/\partial p_5$ and $\partial e/\partial q_3$, so
both vanish. The fourth and fifth lines remove $p_4,q_2$ and $p_3,q_1$ in the
same way. So $e$ is a polynomial in $p_2$, and $vp_2\ne0$ makes it constant.
\end{proof}

By Theorem~\ref{thm:lift} the kernel of $v$ on $R_{21}$ is the line spanned by
the form $F$ constructed there, and $F$ has a simple pole on the chart of
Lemma~\ref{lem:C}.

\begin{calculation}\label{calc:chartC}
(\texttt{boundary.py}) In the chart of Lemma~\ref{lem:C}, at one rational point of $\tau=0$, the Jacobian of the seven outputs
$q_1,\dots,q_6,H_*$ with respect to $b,c,d,e,f,g,\tau$ is not zero, for a fixed cyclic $D$. Modulo a prime, for fixed values of $D$ and of all outputs except
$Q_8$ on $\tau=0$, there are $21$ simple solutions, and $Q_8$ has $21$ different values on them.
\end{calculation}
Simple solutions modulo a prime lift to solutions over an unramified extension of the $p$-adic numbers, and different residues lift to different values. So the last
statement holds in characteristic zero for one choice of the fixed values, and then for general values.

\subsection{Counting poles}

For a prime divisor $E$ of the target let $m_E$ be the sum, over the $136$
labels, of the pole orders of $g$ along $E$. It is the pole order of the
coefficient vector of $\prod_i(T-g_i)$, hence an integer.

\begin{lemma}\label{lem:poles216}
$\sum_Em_E\operatorname{wt}(E)\le216$.
\end{lemma}
\begin{proof}
Let $a\,T^l+\cdots\in S[T]$ be the primitive irreducible equation of $g$. By
Gauss's lemma it generates the kernel of $S[T]\to S[g]$, so it is homogeneous
with $T$ of weight $6$, and $\prod_i(T-g_i)$ is its monic form to the power
$136/l$. By primitivity the left side of the claim is
$(136/l)\operatorname{wt}(a)$. The Hilbert series of $S[g]$ is
$(1-t^{6l+\operatorname{wt}(a)})/(1-t^6)$ times that of $S$, so its leading
coefficient at $t=1$ is $l+\operatorname{wt}(a)/6$ times that of $S$. Choose
$136/l$ homogeneous elements of $R$ independent over $S[g]$. Comparison with
Proposition~\ref{prop:volume} gives
$\frac{136}{l}\bigl(l+\frac{\operatorname{wt}(a)}6\bigr)\le172$.
\end{proof}

\begin{lemma}\label{lem:everyescape}
If a class escapes over a prime divisor $E$ with generically simple spectrum,
then $g$ has a pole along $E$ on that class. Moreover $E$ is preserved by $v$
and $u$, and its weight is divisible by $21$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:somepole} some contraction $G_{ab}$ has a pole at the escaping
place. It lies in the module $M$ of Theorem~\ref{thm:module}. If $v$ or $u$ were
transverse to $E$ at a general point, the vector of generators of $M$ on a
branch would solve a linear system with regular coefficients along an integral
curve through that point, and would extend regularly; so both fields preserve
$E$. A field tangent to $E$ lifts to a field preserving regularity at each
place over $E$: if $t=s^e$ and $v(t)=th$, then $v(s)=sh/e$. Since $M$ is
generated from $1$ and $g$ by $S$, $v$ and $u$, a pole of $G_{ab}$ forces a pole
of $g$. The last claim is Lemma~\ref{lem:semi}.
\end{proof}

\begin{lemma}\label{lem:C}
There is a prime divisor $C$ of weight at least $168$ over which exactly one
class escapes, and $m_C=1$. That class is unramified over $C$, and its $1/J$
vanishes along $C$ to order exactly two.
\end{lemma}
\begin{proof}
Use the chart of Section~\ref{sec:degree} with $a=1$, $h=1/\tau$ and no
perturbation. The seven normalised outputs extend regularly to $\tau=0$, and
Calculation~\ref{calc:chartC} shows that the chart is \'etale at a point of
$\tau=0$. So the closure $C$ of the image of $\tau=0$ is a prime divisor, and
the chart gives one escaping class that is unramified over it. The raw value of
$g$ has degree three in $h$ and is divided by $\rho^2$, which has degree two, so $g$
has a simple pole. The same calculation gives
$21$ distinct values of $Q_8$ on $C$ for general values of the other twelve
observations. The equation of $C$ therefore has degree at least $21$ in $Q_8$
and weight at least $21\cdot8=168$. By Lemma~\ref{lem:poles216} and
$2\cdot168>216$ we get $m_C=1$; with Lemma~\ref{lem:everyescape} this leaves no
second escaping class. In the affine chart whose last spinor coordinate is one,
the other seven are $\tau$ and $\tau$ times the six chart variables, so the
coordinate volume has order $6$ and the norm has order $1$. Hence $\mu$ has
order $6-4=2$. The pulled-back target volume is nonzero along $\tau=0$, so
$1/J=\mu/\pi^*\mathrm{vol}$ has order two.
\end{proof}

\begin{lemma}\label{lem:onlyC}
The function $g$ has no pole over a prime divisor other than $C$. In particular no class
escapes over another prime divisor with generically simple spectrum.
\end{lemma}
\begin{proof}
The second claim follows from the first by Lemma~\ref{lem:everyescape}. Suppose
$g$ has a pole of order $k$ on a prime divisor $\widehat E$ over $E\ne C$, in
the normalisation $Y$ of $\CC^{13}$ in $\operatorname{Frac}R$. We show that the
perturbed maps of Section~\ref{sec:degree} would have degree at least $173$.

As in the proof of Lemma~\ref{lem:everyescape}, both fields preserve $E$, and the elements of $M$ have poles of order at most $k$ along $\widehat E$; this applies to
$G_6,\dots,G_9\in M$. By Lemma~\ref{lem:semi} the equation $e$ of $E$ is semi-invariant.
Consider the map $F_\eta$ with components $p_j$, $Q_3,Q_4,Q_5$ and
\[
 Q_6+\eta(v_6G_6+w_6g),\quad Q_7+\eta v_7G_7,\quad
 Q_8+\eta(v_8G_8+w_8p_2g),\quad Q_9+\eta(v_9G_9+w_9p_3g).
\]
Its components are in $R$ with the weights of the observations, so
Proposition~\ref{prop:volume} bounds its degree by $172$ for small $\eta\ne0$. Lemmas~\ref{lem:rankzero}
and~\ref{lem:rankone} hold for general $(p,u,v,w)$: the raw value of $g$ has
degree at most three in $h$, and in the chart of Lemma~\ref{lem:rankone} the new terms
are divisible by $\eta$, $\eta$ and $\eta^3$. So the limiting equations stay regular
for $w\neq0$, and the nondegenerate solutions at $w=0$ persist for small $w$.

A function in $R$ is regular on $Y$ away from finitely many prime divisors. On
the open set $Y^\circ$ where all of $R$ is regular the map
$Y^\circ\to\operatorname{Spec}R$ is birational and quasi-finite, as its
composite with $F$ is quasi-finite, and $R$ is normal; by Zariski's main theorem it is an
open immersion. So near a general point of $\widehat E$ the complement of
$\widehat E$ consists of classes. Let $(y,t)$ be local coordinates there, with
$\widehat E=\{t=0\}$. The perturbing terms are $t^{-k}(\Psi(y)+O(t))$ with a vector
$\Psi$, supported in the last four slots and linear in $(v,w)$, whose part in
$w$ is $g_0(w_6,0,p_2w_8,p_3w_9)$ with $g_0(y)\ne0$. Put $\eta=\zeta^k$ and
$t=\zeta/z$. The equation $F_\eta=(p,u)$ becomes regular at $\zeta=0$ for
$z\ne0$ and there reads
\[
 \Phi(y,z):=F(y,0)+z^k\,\Psi(y)=(p,u).
\]
The point $F(y,0)$ runs over a dense part of $E$. The derivative $de(\Psi)$ is not zero at a general point of
$E$ for general $w$, by Lemma~\ref{lem:variables}: the
partial derivatives of $e$ have smaller weight, so those that are not zero as
polynomials do not vanish on $E$; neither do $p_2$ and $p_3$, since $\operatorname{wt}(E)\geq21$. So $\Phi$ has rank $13$ at a general
point. For general $(p,u)$ there is therefore a nondegenerate solution $(y,z)$,
and it continues to small $\zeta\ne0$ as a nondegenerate class of $F_\eta$.

This class differs from the $136+36$ classes of Section~\ref{sec:degree}. Along
it the unperturbed value $F$ tends to a point of $E$, which is general in $E$ for general
parameters. Along the $136$ persisting classes $F$ tends to $(p,u)$, which is
not in $E$. Along the $35$ classes of Lemma~\ref{lem:rankzero}, $F$ tends to a
point of $C$; the parameters $(y,z,v,w)$ determine $(p,u)$, so for general parameters
this point is general in $C$ and not in $E$. Along the class of
Lemma~\ref{lem:rankone} the value $G_7$ grows like $\eta^{-2}$, since the raw value is not
zero at the centre of the chart (\texttt{escape.py}), and $F$ is unbounded.
So $F_\eta$ has degree at least $173$, a contradiction. Here one point $(p,u)$ is enough. Near a general $(y,z)$ the map $\Phi$ is a local isomorphism, so the new solution exists for all $(p,u)$ in a nonempty set that
is open in the usual topology. This set meets the dense Zariski open set of those $(p,u)$ for which the other $172$ solutions exist and have the stated limits. Fix $(p,u)$ in both, and then take $\eta$ small.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:branch}}

\emph{The weight of $b$.} We count the zeros and poles of $\prod_iJ_i\in\operatorname{Frac}S$ along prime divisors.
First let the spectrum be generically simple. Where a class does not escape, $J_i$ is the value of the polynomial $\mathcal J$, up to a constant. So it has no pole, and it
has a zero only at a critical class, hence only over $B$. There each of the $36$ folds contributes one: on a fold $\mathcal J$ has a simple zero, $b$ is the square of a local coordinate, and two
labels share the fold. By Lemma~\ref{lem:onlyC} a class escapes only over $C$, and there the single escaping class contributes $-2$ by
Lemma~\ref{lem:C}. On the divisor of repeated spectra $v$ is transverse (Lemma~\ref{lem:transverse}) and $vJ_i=0$; so $J_i$ is
constant on the integral curves of $v$ through a general point and has neither a zero nor a pole. The
product has weight $136\cdot42=5712$. If $B=C$, the escaping class is not a moving one, because it is unramified, so there are $36$ folds. The equation reads $34\beta=5712$, so
$\beta=168$. If $B\ne C$, no class escapes over $B$, and it reads $36\beta-2\operatorname{wt}(C)=5712$, where
$\operatorname{wt}(C)\in\{168,189,210\}$ by Lemmas~\ref{lem:poles216}
and~\ref{lem:semi}; only $168$ gives an integer, and again $\beta=168$.

\emph{The class $v_0$ escapes.} Suppose not. The group of the decomposition of
a place over $B$ normalises its inertia group, which is generated by the
transvection, and therefore fixes $v_0$. So the regular classes labelled $v_0$
form an irreducible divisor in the quotient of the source that maps
birationally to $B$. Let $f_1\in R$ be its equation. Write
\[
 b(F)=\mathcal J^2\prod_kf_k
\]
with distinct irreducible $f_k\in R$, different from $\mathcal J$; the exponent of $\mathcal J$ is two at an
ordinary fold. The fields $V,U$ preserve the critical locus, because their flows commute with $F$; so they preserve $B$ and
$b(F)$. By Lemma~\ref{lem:semi} every $f_k$ is semi-invariant, so $V$ is tangent to $f_k=0$. By Lemma~\ref{lem:transverse} the hypersurface $f_k=0$ is
not the discriminant hypersurface. Hence its general point has simple spectrum and $\mathcal J\ne0$, and $F$ is submersive there
(Lemma~\ref{lem:ramification}). So $f_k=0$ is not contracted and dominates $B$. Let
$n_k$ be the number of labels over $B$ carried by $f_k$, and $n_0=36$ for
$\mathcal J$. The ring $R/(f_k)$ contains a free $S/(b)$-module of rank $n_k$,
so comparing leading coefficients of Hilbert series gives
\[
 \delta_k:=172\deg f_k-n_k\beta\ \ge0,\qquad
 \delta_0:=172\cdot42-36\beta\ge0 .
\]
The labels give $2\cdot36+\sum_kn_k=136-\epsilon$, where $\epsilon\le1$ is the
number of escaping classes over $B$, and the weights give
$2\cdot42+\sum_k\deg f_k=\beta$. Hence
\[
 2\delta_0+\sum_k\delta_k=\beta(172-136+\epsilon)\le37\beta .
\]
With $n_1=1$ this gives $172\deg f_1\le38\beta=6384$, so $\deg f_1\le37$. By Lemma~\ref{lem:semi} the degree of $f_1$ is
divisible by $21$. So $\deg f_1=21$ and $Vf_1=0$, and $f_1=cF$ with $c\ne0$ by
Theorem~\ref{thm:lift}.

We compare weights in the norm $\prod_iF_i\in\operatorname{Frac}S$. Since $F$ is
a polynomial on the source, its poles lie over divisors with an escaping class or over the
repeated-spectrum divisor. The latter is excluded by $vF=0$ and transversality. So poles occur
only over $C$, and there the single escaping class contributes a simple
pole. Its zeros on the source form the one prime divisor $f_1=0$, which maps
birationally and without ramification to $B$. So $\prod_iF_i$ is a constant
times $b$ divided by the equation of $C$, and its weight is
$168-\operatorname{wt}(C)\le0$. But its weight is $136\cdot21=2856$. This is a
contradiction.

Thus $v_0$ escapes over $B$. By Lemma~\ref{lem:onlyC} we have $B=C$, and the
remaining assertions are Lemma~\ref{lem:C} together with the orders just
computed. \qed
\section{The signed operator}\label{sec:signed}

Put $r_i=1/J_i$, $\Delta_r=\operatorname{diag}(r_i)$, and for a vector $f=(f_i)$ of functions of the classes
\[
 (Tf)_i=J_i\sum_jY_{ij}\,r_jf_j,\qquad L(f)=\sum_ir_if_i .
\]
An element $f\in\operatorname{Frac}R$ gives the vector of its values on the $136$ classes. Because $Y$ is invariant under the monodromy group,
$Tf$ is again in $\operatorname{Frac}R$, and $L(f)\in\operatorname{Frac}S$. Lemmas~\ref{lem:J} and~\ref{lem:Y} give
\begin{equation}\label{eq:T}
 T^2=8T+128,\quad XT=TX,\quad L(Tf)=-8L(f),\quad XL(f)=L(Xf)-2c_XL(f)
\end{equation}
for $X=v,u$, since $X(J_i/J_j)=0$; and $T$ is linear over $\operatorname{Frac}S$.

\begin{theorem}\label{thm:signed}
$Tf=16f$ for all $f$ in $M$ and for $f=F$. In particular
\[
 \sum_jY_{ij}r_j=16\,r_i,\qquad \sum_jr_j=0 .
\]
The linear relations with constant coefficients between the $136$ branches $r_i$ are exactly the consequences of the first equation; the branches span a space of dimension $51$.
\end{theorem}

\subsection{Poles}
Let us call $f\in R$ \emph{tame of order $k$} if $f$ belongs to a finitely generated $S$-submodule of $R$ which is preserved by $v$, and if $f$ has a pole of order at most $k$ on the
escaping class over $B$. Elements of $M$ are tame of order one: $g$ has a simple pole by Theorem~\ref{thm:branch}, and the operations $v,u$ do not
raise the order of a pole along a divisor that they preserve. $F$ is tame of order one by Theorem~\ref{thm:lift}. A product of tame elements of orders $k,k'$ is tame of order $k+k'$.

\begin{lemma}\label{lem:tame}
\begin{enumerate}
\item If $f$ is tame of order two, then $Tf\in R$, and $Tf$ has a pole of order at most two on the escaping class.
\item If $f$ is tame of order two, then $L(f)\in S$. So $L(f)=0$ if $f$ has weight less than $42$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) $Tf$ is an invariant rational function on $\operatorname{Sym}_0$, so it suffices to show that it has no pole along a $G_2$-invariant prime divisor $\mathcal D$.
The closure $E$ of $F(\mathcal D)$ is a divisor: $F$ is submersive at a general point of $\mathcal D$, or $\mathcal D$ is the critical hypersurface, which dominates $B$. (A general point of the
discriminant hypersurface is a matrix with a cyclic vector, where $\Theta\ne0$; so Lemma~\ref{lem:ramification} applies to it also. The two hypersurfaces have the same degree $42$, but they differ: $V$ is tangent to the critical one, since $V\mathcal J=0$, and it is not tangent to the other.)

\emph{$E$ is the divisor of repeated spectra.} Follow an integral curve of $v$ through a general point of $E$; it is transverse to $E$. Along the curve the $J_j$ are constants, different from zero. The values $f_j$ are
components of solutions of a linear differential equation with regular coefficients, so they are regular. Hence so is $(Tf)_i$.

\emph{$E\ne B$ has generically simple spectrum.} By Theorem~\ref{thm:branch} no class escapes. So all $f_j$ and $J_j^{\pm1}$ are regular.

\emph{$E=B$.} Let $t$ be a local equation of $B$ and $\sigma=t^{1/2}$. For the escaping class $v_0$, $r_{v_0}f_{v_0}$ is regular since $r_{v_0}$ vanishes to order two. The $63$ other fixed classes contribute regular terms.
For a moving pair $j$, $j'=j+v_0$, the function $r_jf_j$ is a Laurent series $\gamma\sigma^{-1}+\cdots$, and $r_{j'}f_{j'}$ is obtained by $\sigma\mapsto-\sigma$. If the class $i$ is fixed, then
$[x_i,v_0]=0$ and $Y_{ij}=Y_{ij'}$. So the terms $\pm\gamma\sigma^{-1}$ cancel, and $\sum_jY_{ij}r_jf_j$ is regular. If $i$ does not escape, $J_i$ is regular, and so is $(Tf)_i$.
If $i=v_0$, $J_i$ has a pole of order two; this is the last claim of (i). If $i$ is moving, then $J_i$ is divisible by $\sigma$ and the sum has a pole of order at most one in $\sigma$.

(ii) The same expansions show that $L(f)$ is regular along each prime divisor of $\CC^{13}$: along $B$ its order is at least $-1/2$, and it is an integer. The weight of $L(f)$ is that of $f$ minus $42$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:signed}}
By Lemma~\ref{lem:tame}, $T1\in R_0$ is a constant $\alpha$, and \eqref{eq:T} gives $\alpha\in\{16,-8\}$. Next, $\dim R_6=9$ and $\dim S_6=8$, so $R_6=S_6+\CC z_1$.
Hence $Tz_1=\alpha_1z_1+\beta_1$ with $\beta_1\in S_6$. Finally $TF\in R_{21}$ and $v(TF)=T(vF)=0$, so $TF=\alpha_2F$ by Theorem~\ref{thm:lift}. The possible values of
$\alpha_1$ and $\alpha_2$ are again $16$ and $-8$, by \eqref{eq:T} modulo $S$. Values of these integers can be decided at one point.

\begin{calculation}\label{calc:trace}
(\texttt{trace\_ball.py}) At the target of the witness (Section~\ref{sec:witness}) the program encloses all $136$ classes, with radii below $10^{-230}$, using the contraction test of Proposition~\ref{prop:lower} in
complex interval arithmetic with guaranteed error bounds. It uses the sign matrix of Calculation~\ref{calc:parity}. With $f$ the element of \texttt{lift.txt}, it proves the following.
\begin{enumerate}
\item $T1\ne-8$; the vectors $(T+8)z_1$ and $(T+8)f$ are not constant on the $136$ classes.
\item The $136\times135$ matrix of the values of the products of two of the functions $1,z_1,\dots,z_{14},f$, without $f^2$, has rank $135$.
\item The inequalities on $L$ that are stated in Lemma~\ref{lem:cd}.
\end{enumerate}
\end{calculation}

So $\alpha=16$. If $\alpha_1=-8$, then $(T+8)z_1=\beta_1$ would be constant on the fibre. So $\alpha_1=16$, and
\[
 T^2z_1=16(16z_1+\beta_1)+16\beta_1,\qquad (8T+128)z_1=256z_1+8\beta_1
\]
give $\beta_1=0$. If $\alpha_2=-8$, then $(T+8)f=(T+8)G=24\,G$ would be constant on the fibre. So $\alpha_2=16$. Since $T$ commutes with $S$, $v$ and $u$, and $M$ is generated from
$1$ and $z_1$, we have $T=16$ on $M$.

$T1=16$ is the first relation, and its sum over $i$ is $-8\sum r_j=16\sum r_j$.
For the last statement, let $E_{16}$ be the eigenspace of $Y$, of dimension $51$. The span of all vectors $(r_i(y))_i$ is a nonzero subspace of $E_{16}$, and by analytic continuation it is invariant under $O_8^-(2)$
(Theorem~\ref{thm:monodromy}). By Witt's theorem the group has three orbits on ordered pairs of elements of $\mathcal X$: equal, positive and negative. So the algebra of endomorphisms of the permutation representation has
dimension three. The constant vectors, their complement in $E_{-8}$ and $E_{16}$ are three invariant subspaces. So each of them is irreducible, and the span is $E_{16}$. \qed

\begin{corollary}\label{cor:ydy}
For $i,j\in\mathcal X$ we have
\[
 (Y\Delta_rY)_{ij}=\begin{cases}0&\text{if }Y_{ij}=1,\\16\,r_{i+j}&\text{if }Y_{ij}=-1.\end{cases}
\]
\end{corollary}
\begin{proof}
For $x\in\mathbf F_2^8$ put $\widehat r(x)=\sum_j(-1)^{[x_j,x]}r_j$. The entry is $\widehat r(x_i+x_j)$. We know $\widehat r(x_k)=16r_k$, which is the second case. By Parseval's identity
$\sum_x|\widehat r(x)|^2=256\sum_j|r_j|^2$. The elements of $\mathcal X$ already contribute this amount. So $\widehat r(x)=0$ when $Q(x)=0$, which is the first case.
\end{proof}

\begin{corollary}\label{cor:distinct}
Over a general point the $136$ values $J_x$ are different from each other.
\end{corollary}
\begin{proof}
Suppose that $J_x=J_y$ holds identically for some $x\ne y$. By Theorem~\ref{thm:monodromy} and Witt's theorem it then holds for all pairs with the same sign as $x,y$. The graph of all positive pairs is connected, and so is the graph of all
negative pairs: their adjacency matrices $\frac12(Y+\mathbf1\mathbf1^t)-I$ and $\frac12(\mathbf1\mathbf1^t-Y)$ have constant row sums $63$ and $72$, and these eigenvalues are simple, because the others are $7,-5$ and $4,-8$. So all $J_x$ are equal. Each row of $Y$
has $64$ entries $1$ and $72$ entries $-1$, so the equation $\sum_jY_{ij}r_j=16r_i$ would give $64-72=16$, which is false.
\end{proof}
\section{The edge law}\label{sec:edge}

For two classes $i,j$ over the same point put
\[
 A_{ij}=Z_i^t\,\Omega\,Z_j,\qquad B_{ij}=A_{ij}+3500\,(F_i-F_j).
\]
Here $Z_i,F_i$ are the values at the class $i$ of the functions of Theorems~\ref{thm:module} and~\ref{thm:lift}, and $\Omega$ is evaluated at the
common observations. Both $A$ and $B$ are alternating in $i,j$.

\begin{theorem}[Edge law]\label{thm:edge}
Over a general point of $\CC^{13}$, for $i\ne j$ in $\mathcal X$,
\[
 B_{ij}=0\ \text{ if }[x_i,x_j]=0,\qquad
 B_{ij}^2=-\frac{180075}{32}\,\frac{J_iJ_j}{J_{i+j}}\ \text{ if }[x_i,x_j]=1,
\]
where $i+j$ is the class with label $x_i+x_j$.
\end{theorem}

So an explicit polynomial expression in the two matrices decides the sign $Y_{ij}$, and for a negative pair its square is a product of
Jacobians. The law can be stated without the translations $C$ and $G$.

\begin{corollary}\label{cor:shifts}
Fix a class $0$. There are unique numbers $h_i$ with $h_0=0$ such that the numbers
$(z_i-z_0)^t\Omega(z_j-z_0)+h_i-h_j$ satisfy the two equations of Theorem~\ref{thm:edge}. They are equal to $B_{ij}$.
\end{corollary}
\begin{proof}
Since $z_i-z_0=Z_i-Z_0$, we have $(z_i-z_0)^t\Omega(z_j-z_0)=A_{ij}+A_{0i}-A_{0j}$. So $h_i=3500(F_i-F_0)-A_{0i}$ is a solution. The
difference of two solutions is a function on $\mathcal X$ that takes equal values on positive pairs and vanishes at $0$. Let $x\ne x'$ be in $\mathcal X$.
If $m$ is the number of $w$ with $Y_{xw}=Y_{x'w}=1$, then by Lemma~\ref{lem:Y} both values are $-1$ for $m+8$ elements $w$, and
$(Y^2)_{xx'}=2(2m+8)-136=8Y_{xx'}$. So $m=28$ or $m=32$, and the graph of positive pairs is connected.
\end{proof}

\begin{corollary}\label{cor:witness}
The edge law holds at every point of $\CC^{13}$ over which there are $136$ classes with $J_i\ne0$ and simple spectrum, with the labels obtained by continuation from nearby points. In particular it holds
at the target of the witness with the labels of Calculation~\ref{calc:parity}.
\end{corollary}
\begin{proof}
Near such a point the classes are analytic functions of the observations. Both sides of the equations are continuous, and the
labels are locally constant. At the witness the labels are those of the calculation by Theorem~\ref{thm:labels}.
\end{proof}

The proof of Theorem~\ref{thm:edge} has the following plan. We show that on products $Z_kZ_l$ the operator $T$ becomes, up to simple poles,
multiplication by a constant $c$. This produces $135$ functions with a very sparse Gram matrix, whose inverse is polynomial. A projection formula
turns the inverse Gram matrix into an identity for each pair of classes. The terms of this identity are determined up to a finite number of constants, and
these are found on a family of sixteen explicit branches. Throughout, $U_a=T-a$ for a constant $a$.

\subsection{Cancelling double poles}

Let $\mathcal Q$ be the column of the $105$ products $Z_kZ_l$, $k\le l$, and $A^{(2)}_X$ the matrix over $S$ with $X\mathcal Q=A^{(2)}_X\mathcal Q$. Further
$X(ZF)=(A_X+c_X)ZF$. The entries of $\mathcal Q$ and $ZF$ are tame of order two. By Lemma~\ref{lem:tame} the entries of $T\mathcal Q$ and $T(ZF)$ are
in $R$ and have at most double poles at the escape. They satisfy the same linear differential equations, since $T$ commutes with $v,u$ and $S$.

\begin{calculation}\label{calc:symbols}
(\texttt{poles.py}) In the coordinates $(y,\tau)$ of Lemma~\ref{lem:C} let $\overline X$, $a_X$ be as in \eqref{eq:symbol}.
\begin{enumerate}
\item The columns $\varphi$ of polynomials in $y$, $\varphi_{kl}$ of weight $w_k+w_l-12$, that satisfy
$(\overline X-2a_X)\varphi=A^{(2)}_X|_{\tau=0}\,\varphi$ for $X=v,u$, form a space of dimension at most one.
\item The same holds for columns $\psi$, $\psi_k$ of weight $w_k+9$, with $(\overline X-2a_X)\psi=(A_X+c_X)|_{\tau=0}\,\psi$.
\end{enumerate}
\end{calculation}
For (i) the program forms the equations whose terms have weight at most $19$, evaluated at $60$ points modulo a prime. They have a one-dimensional space of solutions.
In the weights of $\mathcal Q$ above $16$ the constant coefficients of the matrices $A_X^{(2)}$ express each product by derivatives of products of smaller weight and by
products of smaller weight; so the components of weight above $19$ are determined by the others. For (ii) the same is true from the third entry on, and the equations for the first three
entries have a one-dimensional space of solutions at $1750$ points.
In both cases the space of solutions over $\QQ$ has a basis of integral vectors that remain independent modulo the prime. So its dimension is at most the one found modulo the prime.

The coefficient of $\tau^{-2}$ of $Z_1^2$ and that of $Z_1F$ are not zero, by Lemma~\ref{lem:C} and Theorem~\ref{thm:lift}. (Recall that $g=\gamma z_1+{}$an element of $S_6$ with $\gamma\neq0$.)
Hence there are constants $c$ and $d$ such that
\begin{equation}\label{eq:simple}
 U_c\mathcal Q\quad\text{and}\quad U_d(ZF)\quad\text{have at most simple poles at the escape.}
\end{equation}
By Theorem~\ref{thm:signed}, $U_a=16-a$ on $M$ and on $F$; so \eqref{eq:simple} is also true for products of the untranslated functions $z_k$, $f$.

\begin{lemma}\label{lem:cd}
$|c-8|<10^{-66}$ and $|d-c|<10^{-47}$. Moreover $L(F^2)$ and $L(U_cZ_1\cdot U_d(Z_{14}F))$ are constants different from zero.
\end{lemma}
\begin{proof}
Let $x=z_1$, $y=z_2$. The functions $U_cx^2$, $U_c(xy)$, $U_d(xf)$ have at most simple poles, so products of two of them are tame of order
two. Their $L$ is in $S$, and it is zero if the weight is less than $42$. So
\[
 L\bigl((U_cx^2)^2\bigr)=0,\qquad L\bigl(U_cx^2\cdot U_c(xy)\bigr)=0,\qquad L\bigl(U_cx^2\cdot U_d(xf)\bigr)=0,
\]
the weights being $24$, $25$ and $39$. At the target of the witness the first two equations are quadratic equations for $c-8$ with known coefficients. Eliminating $(c-8)^2$
gives a linear equation. In \texttt{trace\_ball.py} its leading coefficient has absolute value larger than $10^{26}$, and it gives the first inequality. The third equation is linear in $d$, and its leading coefficient
$L(U_cx^2\cdot xf)$ is not zero; it gives the second inequality. The same program proves $L(f^2)\ne0$ and $L(U_cz_1\cdot U_d(z_{14}f))\ne0$.

$L(F^2)$ and $L(U_cZ_1\cdot U_d(Z_{14}F))$ have weight zero, so they are constants. They are equal to the values with $f$ and $z$, as all
other terms in the expansion vanish: these are products of elements of $S$ with $L(1)$, $L(z_k)$, $L(f)$, $L(z_1z_{14})$, $L(z_1f)$ or $L(U_d(z_{14}f))=(-8-d)L(z_{14}f)$, which have weight less than $42$.
\end{proof}

In particular $c,d\notin\{16,-8\}$, and $T^2=8T+128$ shows that $U_c$ is invertible. Put
\[
 s=c-8,\qquad k=(16-c)(8+c),\qquad\text{so that}\quad k\,U_c^{-1}=s+T .
\]

\subsection{A sparse Gram matrix}

Put $V=U_c^{-1}U_d(ZF)$. It is a combination of $ZF$ and $T(ZF)$, so $V\in R^{14}$, and $XV=(A_X+c_X)V$. Let
\[
 \mathcal W=(Z,\mathcal Q,F,V)^t
\]
be the column of these $14+105+1+14=134$ functions, and $\mathcal G=L(U_c\mathcal W\cdot U_c\mathcal W^t)$. All entries of $U_c\mathcal W$ have at most simple poles. So
$\mathcal G$ is a matrix over $S$, and the entry for functions of weight $a,a'$ has weight $a+a'-42$. By \eqref{eq:T} each block $\mathcal G_{PP'}$ of it satisfies
$X\mathcal G_{PP'}=A_P\mathcal G_{PP'}+\mathcal G_{PP'}A_{P'}^t-2c_X\mathcal G_{PP'}$, if $XP=A_PP$.

\begin{calculation}\label{calc:gram}
(\texttt{gram.py}) The system of these equations for both fields, with the unknown blocks polynomials of the indicated weights, has only the zero solution for the blocks $Z\mathcal Q$ and $\mathcal QF$. It has a
one-dimensional space of solutions for the block $ZV$.
\end{calculation}
This is exact linear algebra over $\QQ$ in $12$, $159$ and $277$ unknowns.

\begin{proposition}\label{prop:gram}
In the order $(Z,\mathcal Q,F,V)$ the matrix $\mathcal G$ has the form
\[
 \mathcal G=\begin{pmatrix}0&0&0&\lambda\Omega^{-1}\\0&*&0&*\\0&0&\phi&*\\ *&*&*&*\end{pmatrix},
\]
with constants $\lambda,\phi\ne0$. Its determinant is a nonzero constant. The entries of $U_c\mathcal W$ and the constant function $1$ span, over a general point, the
space $1^\perp=\{f:L(f)=0\}$ of functions on the $136$ classes.
\end{proposition}
\begin{proof}
The blocks $ZZ$ and $ZF$ have weights at most $30-42$ and $36-42$, so they vanish. The zeros for $Z\mathcal Q$ and $\mathcal QF$ are Calculation~\ref{calc:gram}. By \eqref{eq:omega},
$X\Omega^{-1}=A_X\Omega^{-1}+\Omega^{-1}A_X^t-c_X\Omega^{-1}$, which is the equation for the block $ZV$, and the entries have the correct weights. So this block is $\lambda\Omega^{-1}$. Its
entry for $Z_1$ and $V_{14}$ is $L(U_cZ_1\cdot U_d(Z_{14}F))\ne0$; so $\lambda\neq0$. The entry $\phi$ is $(16-c)^2L(F^2)\ne0$.

The functions $1,Z,\mathcal Q,F$ are linearly independent over $\operatorname{Frac}S$ by Calculation~\ref{calc:trace}(ii). Since $U_c$ is invertible, so are their images. A linear relation between these images and
$U_cV$ would, paired with $U_cZ$, give $\lambda\Omega^{-1}a=0$ for the coefficients $a$ of $U_cV$; so $a=0$. We get $135$ independent functions. All of them are in $1^\perp$, because $L(U_cf)=-(8+c)L(f)$
and the weights of $1,Z,\mathcal Q,F,ZF$ are less than $42$. So they are a basis of $1^\perp$. The form $(f,f')\mapsto L(ff')$ is nondegenerate on all functions, and its radical on $1^\perp$ is the line of constants. Hence
$\det\mathcal G\ne0$. The weights of the entries of $\mathcal W$ have sum $147+15\cdot147+21+(147+14\cdot21)=134\cdot21$. So the determinant has weight
$2\cdot134\cdot21-134\cdot42=0$.
\end{proof}

Put $H=k^2\mathcal G^{-1}$, a matrix over $S$. From the zero blocks of $\mathcal G$ we read off
\[
 H_{\mathcal QV}=0,\quad H_{FV}=0,\quad H_{VV}=0,\quad H_{\mathcal QF}=0,\qquad H_{ZV}=\mu\,\Omega,\quad H_{FF}=b,
\]
with constants $\mu,b\neq0$. (The rows $Z$ of $\mathcal GH=k^2$ give $H_{VZ}$ and the zeros of $H_{V\bullet}$; then the row $F$ gives $H_{F\mathcal Q}$ and $H_{FF}$.)

\subsection{An identity for each pair}

Let $\Delta f=f_i-f_j$ for a fixed pair $i\neq j$.

\begin{proposition}\label{prop:pair}
\[
 (\Delta\mathcal W)^tH\,\Delta\mathcal W=\begin{cases}\alpha\,(J_i+J_j)&\text{if }Y_{ij}=1,\\[2pt]
 \beta\,(J_i+J_j)-32\,\dfrac{J_iJ_j}{J_{i+j}}&\text{if }Y_{ij}=-1,\end{cases}\qquad \alpha=s^2,\ \ \beta=s^2+4s .
\]
\end{proposition}
\begin{proof}
Let $\Phi$ be the $136\times134$ matrix of values of $\mathcal W$, $\Psi=U_c\Phi$, and $l=e_i-e_j$, a difference of two unit vectors. Then $\mathcal G=\Psi^t\Delta_r\Psi$ and $k\Phi=(s+T)\Psi$,
where $T=\Delta_r^{-1}Y\Delta_r$. So
\[
 k\,\Phi^tl=\Psi^t(s+\Delta_rY\Delta_r^{-1})l=\Psi^t\Delta_re,\qquad e=(s+Y)\Delta_r^{-1}l .
\]
By Theorem~\ref{thm:signed}, $L(e)=s\sum_ml_m+16\sum_ml_m=0$. So $e=\Psi x+a\mathbf 1$ by Proposition~\ref{prop:gram}. Since $\mathbf 1$ is orthogonal to $1^\perp$, which contains $\mathbf 1$,
we get $\Psi^t\Delta_re=\mathcal Gx$ and
\[
 k^2\,l^t\Phi\,\mathcal G^{-1}\Phi^tl=x^t\mathcal Gx=e^t\Delta_re
 =l^t\Delta_r^{-1}\bigl(s^2\Delta_r+s(Y\Delta_r+\Delta_rY)+Y\Delta_rY\bigr)\Delta_r^{-1}l .
\]
Denote by $m$ the symmetric matrix on the right between $l^t$ and $l$. Since $(Y\Delta_rY)_{ii}=\sum r_j=0$, we have $m_{ii}=(s^2+2s)J_i$, and
$m_{ij}=sY_{ij}(J_i+J_j)+J_iJ_j(Y\Delta_rY)_{ij}$. The result $m_{ii}+m_{jj}-2m_{ij}$ follows from Corollary~\ref{cor:ydy}.
\end{proof}

Put $E=H_{\mathcal Q\mathcal Q}$ and
\[
 W=\Omega^{-1}\bigl(H_{ZZ}Z+2H_{Z\mathcal Q}\mathcal Q+2H_{ZF}F+2H_{ZV}V\bigr)\in R^{14}.
\]
Then the left side in Proposition~\ref{prop:pair} is
\begin{equation}\label{eq:left}
 (\Delta\mathcal Q)^tE\,\Delta\mathcal Q+b\,(\Delta F)^2+(\Delta Z)^t\,\Omega\,\Delta W .
\end{equation}
The equation for $\mathcal G$ gives $XH=2c_XH-A^tH-HA$, where $A$ is the block diagonal matrix with $X\mathcal W=A\mathcal W$. So
\begin{equation}\label{eq:EW}
 XE=2c_XE-(A^{(2)}_X)^tE-EA^{(2)}_X,\qquad XW=(A_X+c_X)W .
\end{equation}
$E_{PP'}$ has weight $42-\operatorname{wt}P-\operatorname{wt}P'$, and $W_j$ has weight $21+w_j$. We now determine the solutions of these equations.

\subsection{A finite number of unknowns}

\emph{The matrix $E$.} Let us regard a symmetric matrix $E$ as the element $\sum E_{PP'}P\cdot P'$ of $S\otimes\operatorname{Sym}^2\mathcal V$, where $\mathcal V$ is the space with basis the $105$ symbols $Z_kZ_l$. Two solutions of
\eqref{eq:EW} are known. The first is $\Omega$ squared, as the form
\[
 -\tfrac12\sum\Omega_{kk'}\Omega_{ll'}\,(Z_kZ_l)\cdot(Z_{k'}Z_{l'}).
\]
The second comes, by symmetrisation, from a homogeneous quartic polynomial $P(Z)$ over $S$ of weight $42$ with $XP=2c_XP$, scaled as in \texttt{forms.py}. If $P(\cdot,\cdot,\cdot,\cdot)$ is the symmetric
$4$-linear form with $P(Z,Z,Z,Z)=P(Z)$, the values of the two solutions on $\Delta\mathcal Q$ are
\begin{equation}\label{eq:values}
 (Z_i^t\Omega Z_j)^2\qquad\text{and}\qquad P(Z_i)+P(Z_j)-2P(Z_i,Z_i,Z_j,Z_j).
\end{equation}

\begin{calculation}\label{calc:pairing}
(\texttt{forms.py}) There is such a $P$, unique up to a factor; it is constructed and its two equations are verified exactly over $S$. The constant parts of \eqref{eq:EW}, for the $425$ entries of $E$ of weight zero, have a
space of solutions of dimension two. The constant part of $v$, as a map
$\operatorname{Sym}^2\mathcal V\to\operatorname{Sym}^2\mathcal V$ of weight one, is injective in the weights $24,\dots,41$.
\end{calculation}
So $E=e_0E_0+e_1E_1$ with constants $e_0,e_1$, where $E_0,E_1$ are the two solutions above. Indeed, they are independent: put $Z_j=0$ in the two values \eqref{eq:values}. The first becomes $0$ and the second becomes $P(Z_i)\ne0$, and the first is not identically zero. If a solution $E$ of \eqref{eq:EW} has no entries of weight zero, let $n>0$ be the
smallest weight of a nonzero entry. In the entries of weight $n$ of the equation for $v$ only the entries of $E$ of weight $n$, multiplied by constants, can occur. So the component of $E$ in $S_n\otimes(\operatorname{Sym}^2\mathcal V)_{42-n}$ is in the kernel
of the constant part of $v$, and it is zero.

\emph{The vector $W$.} Let $\mathsf f=W_1\in R_{27}$. The first entry of $Z$ satisfies $(v^2+168u+3472p_2)Z_1=0$. The corresponding equation for $W$ is
\begin{equation}\label{eq:scalar}
 \mathcal L\mathsf f:=\bigl(v^2+168\,(u+91p_2)+3472\,p_2\bigr)\mathsf f=0 .
\end{equation}
The other entries of $W$ are obtained from $\mathsf f$ by the operations $v$, $u$ and $S$, as in the proof of Theorem~\ref{thm:module}(i). In particular, if $\mathsf f\in S$, then $W\in S^{14}$ and $\Delta W=0$.

So each triple $(E,b,W)$ is given by an element of
\[
 \mathcal E=R_{27}\oplus\CC^6\ni(\mathsf f,e_0,e_1,b,\alpha,\beta,\delta),\qquad \dim\mathcal E=10445+6 .
\]
We look for the elements for which \eqref{eq:scalar} holds and \eqref{eq:left} is $\alpha(J_i+J_j)$ for positive pairs and $\beta(J_i+J_j)-\delta J_iJ_j/J_{i+j}$ for negative pairs. Let $\mathcal S\subset\mathcal E$ be the space of these elements. By Proposition~\ref{prop:pair}
it contains an element with $(\alpha,\beta,\delta)=(s^2,s^2+4s,32)$.

\subsection{Sixteen branches along an arc}

Consider the spectrum $(-4,-3,-2,-1,1,4,5)$ and, for small $t$, the classes given by the spinors $(1,-x)$, $x=mt\,(1,\dots,1)$, $m=12851177472$. At $t=0$ the three-form is $C$ itself in a diagonal frame.
The group of diagonal sign changes that fix it has order eight, and each of the sixteen cosets of sign vectors $\varepsilon\in\{\pm1\}^7$ gives a branch $x=mt(\varepsilon+O(t))$ with the same observations.

\begin{calculation}\label{calc:arc}
\begin{enumerate}
\item (\texttt{arc\_labels.py}) For all complex $t$ with $m|t|\le10^{-6}$ the contraction test, with error bounds that are uniform in $t$, gives exactly one solution near each of the sixteen $\varepsilon$. So the branches are analytic functions on this disc. At $mt=10^{-6}$ the curve of Section~\ref{sec:labels}
satisfies the conclusions of Lemma~\ref{lem:curve}, and the parity test of Lemma~\ref{lem:switch} is carried out for all $120$ pairs. The result is a partition of the branches into two sets $\mathcal P,\mathcal N$ of eight, such that
$p(i,j)=0$ for pairs in the same set and $p(i,j)=1$ for the others.
\item (\texttt{arcs.py}, \texttt{arc\_exact.py}) The power series of $Z_i$, $F_i$, $J_i$ and of the observations are computed with rational coefficients, modulo $t^{15}$ or higher. We have $J_i=t^7D_i$, $D_i(0)\ne0$ and $Z_i-Z_j=O(t^3)$.
\end{enumerate}
\end{calculation}

\begin{lemma}\label{lem:sums}
Let $a\in\mathcal P$. For elements of $\mathcal S$ the value $\mathsf U_{ij}$ of \eqref{eq:left} on pairs of these branches satisfies
\begin{align}
 \mathsf U_{aj}&=\alpha\,(J_a+J_j)\qquad(j\in\mathcal P,\ j\neq a),\label{eq:pos}\\
 \sum_{j\in\mathcal N}r_j\,\mathsf U_{aj}&=\beta\Bigl(J_a\sum_{j\in\mathcal N}r_j+8\Bigr)+\delta\,J_a\!\!\sum_{j\in\mathcal P\cup\mathcal N}\!\!r_j .\label{eq:neg}
\end{align}
\end{lemma}
\begin{proof}
For small $t\neq0$ outside a finite set the sixteen classes are distinct with $J_i\neq0$. At the point $mt=10^{-6}$ the contraction test shows that $F$ is submersive at the sixteen classes, so they continue as analytic branches to all nearby observations. The conclusions of Lemma~\ref{lem:curve} are open conditions and hold there. By Proposition~\ref{prop:sign}, applied to two branches at a time, the parities at nearby general points are the same. We do not need to know how many other classes there are over the point of the arc. So at general points near the arc the sixteen classes have
labels with $[x_i,x_j]=0$ inside $\mathcal P$ and $\mathcal N$ and $[x_i,x_j]=1$ across. We show \eqref{eq:pos} and \eqref{eq:neg} at such points. Then they hold on the arc near $mt=10^{-6}$ by continuity, and as identities of power series by analytic continuation.

\eqref{eq:pos} is clear. For $j\in\mathcal N$, multiply the equation for the negative pair by $r_j$ and sum. This gives \eqref{eq:neg}, with $-\delta J_a\sum_{j\in\mathcal N}r_{a+j}$ as the last term. It remains to show
\[
 \sum_{j\in\mathcal N}r_{a+j}=-\sum_{j\in\mathcal P\cup\mathcal N}r_j .
\]
For $i,i'\in\mathcal P$ we have $Q(x_i+x_{i'})=1+1+0=0$, and $x_i+x_{i'}$ is orthogonal to all labels in $\mathcal P$. So the vectors $x_i+x_{i'}$ span a totally singular subspace. It has at least eight elements, and the maximal
totally singular subspaces of a form of minus type in dimension eight have dimension three. So $\mathcal P=x_a+\Lambda$ with $\Lambda$ totally singular of dimension three, and in the same way $\mathcal N=x_{a'}+\Lambda'$. By bilinearity $\Lambda$ and $\Lambda'$ are orthogonal. So $\Lambda+\Lambda'$ is totally singular, and $\Lambda=\Lambda'$.
For $x\in\mathcal X$ the sum $\sum_{i\in\mathcal P\cup\mathcal N}(-1)^{[x_i,x]}$ is zero unless $x\in\Lambda^\perp$. The quotient $\Lambda^\perp/\Lambda$ is an anisotropic plane, so $\mathcal X\cap\Lambda^\perp$ consists of the three cosets of $x_a$, $x_{a'}$ and $x_a+x_{a'}$. On the first two the sum is $8-8=0$, and
on the third it is $-16$. So the sum of the equations $\sum_jY_{ij}r_j=16r_i$ over $i\in\mathcal P\cup\mathcal N$ is
$-16\sum_{j\in\mathcal N}r_{a+j}=16\sum_{i\in\mathcal P\cup\mathcal N}r_i$.
\end{proof}

\begin{calculation}\label{calc:finite}
(\texttt{stack.py}, \texttt{third\_exact.py}) Consider the following linear equations on $\mathcal E$: the equation \eqref{eq:scalar} at $10900$ fixed integral matrices (both programs compare them with a checksum), the equation \eqref{eq:pos} for one pair $a,j$ modulo $t^{14}$, and \eqref{eq:neg} for the same $a$ modulo $t^{15}$.
\begin{enumerate}
\item The rank of the system is at least $10440+8=10448$. So the space of solutions has dimension at most three.
\item The following three elements are solutions.
\[
\begin{array}{c|ccccccc}
&\mathsf f&e_0&e_1&b&\alpha&\beta&\delta\\\hline
\mathbf s_1&\mathsf f_1\in S_{27}&0&0&0&0&0&0\\
\mathbf s_2&7000\,Z_1F&1&0&3500^2&0&0&180075/32\\
\mathbf s_3&\mathsf f_3&-\kappa&\kappa&880000/147&2/3&1&0
\end{array}\qquad \kappa=\frac{8}{180075}.
\]
\end{enumerate}
\end{calculation}
In (i) the rank is computed modulo a prime. The $10847$ monomials of weight $27$ in $38$ explicit invariants have rank $10445=\dim R_{27}$ at the $10900$ matrices, so they span $R_{27}$. The system has coefficients that are rational and integral at the prime. So its rational
rank is at least the rank modulo the prime. To evaluate $\Delta W$ on the branches the program uses the values of $v^h\mathsf f$, $0\le h\le13$. These are linear combinations of the entries of $W$ whose matrix is invertible at $t=0$.

In (ii), $\mathsf f_1$ is the polynomial of the file \texttt{target.txt}. It satisfies \eqref{eq:scalar} identically, and all its other equations are $0=0$.
For $\mathbf s_2$, the vector $W=7000\,ZF$ satisfies \eqref{eq:EW}. As $\Omega$ is alternating,
$(\Delta Z)^t\Omega\,\Delta(ZF)=A_{ij}\,\Delta F$. So \eqref{eq:left} is
\begin{equation}\label{eq:square}
 A_{ij}^2+7000\,A_{ij}\,\Delta F+3500^2(\Delta F)^2=B_{ij}^2 .
\end{equation}
\texttt{arc\_exact.py} verifies \eqref{eq:pos}, in the form $B_{aj}=0$, and \eqref{eq:neg} with $\delta=180075/32$, in rational arithmetic.
The function $\mathsf f_3$ is given by $10445$ rational numbers in \texttt{third.txt}. For it \texttt{third\_exact.py} verifies the equations \eqref{eq:pos} and \eqref{eq:neg} in rational arithmetic. It verifies \eqref{eq:scalar} at the $10900$ matrices modulo primes whose product is larger than twice an explicit bound for the
numerators. So these values are exactly zero. We do not need, and do not claim, that $\mathbf s_3$ belongs to $\mathcal S$.

\subsection{Proof of Theorem~\ref{thm:edge}}
The elements $\mathbf s_1,\mathbf s_2,\mathbf s_3$ are linearly independent. So they are a basis of the space of solutions of the finite system, which contains $\mathcal S$. Therefore $3\alpha=2\beta$ for all elements of $\mathcal S$. For the element of
Proposition~\ref{prop:pair} this says $3s^2=2s^2+8s$, so $s=0$ or $s=8$. The second is excluded by Lemma~\ref{lem:cd}. So $s=0$ and $\alpha=\beta=0$. Comparing $\alpha$ and $\delta$ we see that this element is $\frac{32\cdot32}{180075}\,\mathbf s_2+a\,\mathbf s_1$ for some constant $a$. The term $a\,\mathbf s_1$ does not contribute to
\eqref{eq:left}, as its $W$ is in $S^{14}$. So by \eqref{eq:square} the left side of Proposition~\ref{prop:pair} is
\[
 \frac{32\cdot32}{180075}\,B_{ij}^2
\]
for \emph{every} pair of classes over a general point. The right side is zero if $Y_{ij}=1$ and $-32J_iJ_j/J_{i+j}$ if $Y_{ij}=-1$. \qed

\begin{remark}
We find $c=8$, so $T$ acts on the leading coefficients of the double poles as the constant $8$. The numerical bound in Lemma~\ref{lem:cd} is used only to exclude $c=16$, $c=-8$ and a few zeros.
\end{remark}
\section{One vector of length sixteen}\label{sec:vector}

For $f\in\CC^{16}$ with coordinates $f_u$, $u\in\mathbf F_2^4$, and $i=(\alpha,\beta)\in\mathbf F_2^8$ let
\[
 (P_if)_u=(-1)^{\beta\cdot u}f_{u+\alpha}.
\]
These are products of Pauli matrices. They satisfy $P_iP_{i'}=(-1)^{\alpha\cdot\beta'}P_{i+i'}$ and $P_i^t=(-1)^{q(i)}P_i$. In this section the class with label $x\in\mathcal X$ is denoted by $x$. Put
$\sigma_x=(-1)^{[x,o]}$. The index $x+o$ is a zero of $q$, so $P_{x+o}$ is symmetric. These are $136$ symmetric matrices. Let $J_o$ be the Jacobian at the class with label $o$.

\begin{theorem}\label{thm:vector}
Over a general point of $\CC^{13}$, and at the target of the witness, there is a vector $T\in\CC^{16}$ such that
\begin{equation}\label{eq:quartics}
 \bigl(T^tP_{x+o}T\bigr)^2=\sigma_x\,\frac{J_o}{J_x}\qquad\text{for all }x\in\mathcal X .
\end{equation}
Moreover $T$ and a square root $\gamma$ of $-\frac{180075}{32}J_o$ can be chosen such that, with $t_x=T^tP_{x+o}T$,
\begin{equation}\label{eq:roots}
 B_{xy}\,t_x\,t_y=\gamma\,e_{xy}\,t_{x+y}\qquad\text{if }[x,y]=1,
\end{equation}
where the signs $e_{xy}$ are defined by $P_{x+o}P_o^{-1}P_{y+o}=e_{xy}P_{x+y+o}$.
\end{theorem}

So the $136$ weights $1/J_x$ are, up to a common factor and the signs $\sigma_x$, the squares of $136$ quadratic forms at one point of $\mathbf P^{15}$. The quadratic forms do not depend on the
observations. They are the ones that occur in the theory of theta functions of genus four, and their squares span the $51$-dimensional space of invariant quartics of the Heisenberg group; see van Geemen \cite[\S3.8]{vG}.
We do not claim that $T$ is a vector of theta constants.

Put $K=-180075/32$ and fix $\gamma$ with $\gamma^2=KJ_o$. The matrix $P_o$ is alternating and $P_o^{-1}=-P_o$. Let $U_x=P_o^{-1}P_{x+o}$. The product rule gives
\[
 U_x^2=-\sigma_x,\qquad U_yU_x=(-1)^{[x,y]}U_xU_y,\qquad U_xU_y=e_{xy}U_{x+y}\ \text{ if }[x,y]=1 .
\]
So $e_{yx}=-e_{xy}$, and $U_y\,(U_xU_y)=-U_xU_y^2$ gives $e_{y,x+y}=\sigma_y\,e_{xy}$. If $[x,y]=0$, then $P_{x+o}P_o^{-1}P_{y+o}$ is skew symmetric. (\texttt{pasch.py} also confirms these signs by listing all cases.)

\subsection{Choosing the square roots}

\begin{lemma}\label{lem:roots}
There are numbers $t_x$, $x\in\mathcal X$, with $t_x^2=\sigma_xJ_o/J_x$ and \eqref{eq:roots}.
\end{lemma}
\begin{proof}
Let $\mathbf L$ be the field generated over $\CC(\CC^{13})$ by all values at the $136$ classes of elements of $R$. It is a Galois extension with the monodromy group $O_8^-(2)$ by Theorem~\ref{thm:monodromy}. An element $g$ of the group maps $J_x$ to $J_{gx}$ and
$B_{xy}$ to $B_{gx,gy}$, and fixes $\pm1$.

Choose any square roots $t_x$ in an algebraic closure, and for $[x,y]=1$ let
\[
 s_{xy}=\frac{B_{xy}t_xt_y}{\gamma\,e_{xy}t_{x+y}} .
\]
Since $\sigma_x\sigma_y=\sigma_{x+y}$, the edge law gives $s_{xy}^2=1$. Both $B$ and $e$ are alternating, so $s_{yx}=s_{xy}$. We call the sets $\{x,y,x+y\}\subset\mathcal X$ with $[x,y]=1$ \emph{lines}.

\emph{The signs belong to lines.} With $z=x+y$ and $e_{yz}=\sigma_ye_{xy}$ we find
\[
 \frac{s_{xy}}{s_{yz}}=\frac{B_{xy}J_z}{B_{yz}J_x}\in\mathbf L .
\]
This is a sign $\epsilon(x,y)$. Since $\epsilon(gx,gy)=\epsilon(x,y)$, and the group is transitive on the pairs with $[x,y]=1$, as shown below, it does not depend on the pair. The product of the three ratios for $(x,y),(y,z),(z,x)$ is one. So $\epsilon^3=1$ and $\epsilon=1$.

\emph{Four lines.} Let $[x,y]=[x,u]=1$, $[y,u]=0$, $y\ne u$, and $w=x+y+u\in\mathcal X$. The four lines through the pairs $(x,y)$, $(x,u)$, $(x+y,u)$, $(x+u,y)$ contain six points, each on two of the lines. From $U_yU_u=U_uU_y$ we get
$e_{xy}e_{x+y,u}=e_{xu}e_{x+u,y}$. So
\[
 s_{xy}s_{xu}s_{x+y,u}s_{x+u,y}=\frac{B_{xy}B_{xu}B_{x+y,u}B_{x+u,y}}{\gamma^4}\cdot\frac{t_x^2t_y^2t_u^2}{t_w^2}
 =\frac{B_{xy}B_{xu}B_{x+y,u}B_{x+u,y}\,J_w}{K^2J_xJ_yJ_u}\in\mathbf L .
\]
Again this sign is the same for all such triples by transitivity. Consider the five vectors $\mathtt{00},\mathtt{01},\mathtt{12},\mathtt{15},\mathtt{30}$. The sums of two different ones are in $\mathcal X$. Every three of the five vectors give a line, and every four of them give a configuration of four
lines as above. The product of the five signs contains each of the ten lines twice. So the common sign has fifth power one, and it is one.

\emph{Transitivity.} For $d\in\mathcal X$ the map $v\mapsto v+[v,d]d$ is in $O(Q)$. If $x,x'\in\mathcal X$ and $[x,x']=1$, then $d=x+x'$ is in $\mathcal X$ and exchanges them. If $[x,x']=0$ we use an element $z\in\mathcal X$ with $[x,z]=[x',z]=1$; it exists by the count in the
proof of Corollary~\ref{cor:shifts}. Fix $x$, and let $[x,y]=[x,y']=1$, $y\neq y'$. If $[y,y']=1$, then $d=y+y'$ fixes $x$ and maps $y$ to $y'$. If $[y,y']=0$ we go through $x+y$, using $d=x$ and then $d=x+y+y'$. Now fix $x$ and $y$.
The possible $u$ are the vectors $y+d$, where $d\neq0$, $Q(d)=0$ and $d\in\langle x,y\rangle^\perp$. Two such vectors $d,d'$ with $[d,d']=1$ are exchanged by the map for $d+d'$, which fixes $x$ and $y$. If $[d,d']=0$ and $d\ne d'$, there is a vector $e$ in the nondegenerate space $\langle x,y\rangle^\perp$ with $[e,d]=[e,d']=1$.
Replacing $e$ by $e+d$ if necessary we get $Q(e)=0$, and we go through $e$.

\emph{Correcting the signs.} Write signs additively. Changing the sign of one $t_x$ changes the signs of all lines through $x$. Let $D$ be the incidence matrix of lines and points over $\mathbf F_2$ and let $C'$ be the matrix whose rows are the sums of four lines as above. Then $C'D=0$.
By Calculation~\ref{calc:pasch} the kernel of $C'$ is the image of $D$. The vector of our signs is in the kernel of $C'$. So we can change the signs of the $t_x$ such that all $s_{xy}$ are one.
\end{proof}

\begin{calculation}\label{calc:pasch}
(\texttt{pasch.py}) There are $1632$ lines and $14280$ configurations of four lines. The ranks over $\mathbf F_2$ are $128$ for $D$ and $1504=1632-128$ for $C'$.
\end{calculation}
This is a special case of \cite[Proposition~5.1]{BCCHP}. We only use the computation.

\subsection{From rank sixteen to a vector}

\begin{proposition}\label{prop:rank}
Let $t=(t_x)_{x\in\mathcal X}$ be a nonzero vector of complex numbers and let $M(t)$ be the matrix with entries $e_{xy}t_{x+y}$ if $[x,y]=1$ and $0$ if $[x,y]=0$. If $M(t)$ has rank at most sixteen, there is $T\in\CC^{16}$ with $t_x=T^tP_{x+o}T$ for all $x$.
\end{proposition}
\begin{proof}
Since $\operatorname{tr}P_i=0$ for $i\neq0$, the $136$ matrices $P_{x+o}$ satisfy $\operatorname{tr}P_{x+o}P_{y+o}=16\,\delta_{xy}$. So they are a basis of the symmetric $16\times16$ matrices. Put $S=\frac1{16}\sum_xt_xP_{x+o}$; then $\operatorname{tr}(P_{x+o}S)=t_x$. The
bilinear form $(X,X')\mapsto\operatorname{tr}(XP_o^{-1}X'S)$ on symmetric matrices has the matrix $M(t)$ in this basis, because the trace of a product of a skew and a symmetric matrix is zero. Its rank is the rank of the map that sends $X'$ to the symmetric part of $P_o^{-1}X'S$, which is
$\frac12(P_o^{-1}X'S-SX'P_o^{-1})$. Multiply by $P_o$ on both sides. Since $P_oP_o^{-1}X'SP_o=X'SP_o$ and $(P_oS)^t=-SP_o$, we see that the rank of $M(t)$ is the rank of
\[
 \mathcal A(X)=AX+XA^t,\qquad A=P_oS,
\]
on symmetric matrices. Here $A\neq0$ and $\operatorname{tr}A=0$, so $A$ is not a scalar.

Let $\mathbf W=\CC^{16}$, and $v\odot w=\frac12(vw^t+wv^t)$; then $\mathcal A(v\odot w)=Av\odot w+v\odot Aw$. Choose $v$ such that $v$ and $Av$ are independent. The map $\mathcal A$ is injective on $v\odot\mathbf W$: if $Av\odot w+v\odot Aw=0$, we look at this in
$\operatorname{Sym}^2(\mathbf W/\langle v\rangle)$ and find $w\in\langle v\rangle$; then $2w\odot Av=0$ and $w=0$. So the rank is at least sixteen. If it is sixteen, $\mathcal A(v\odot\mathbf W)$ is the whole image.

Let $\mathbf D=\langle v,Av\rangle$. The image becomes zero in $\operatorname{Sym}^2(\mathbf W/\mathbf D)$. In particular $w\odot Aw$ becomes zero. So $Aw\in\mathbf D$ for $w\notin\mathbf D$. These $w$ span $\mathbf W$, and $A\mathbf W\subset\mathbf D$. Now pass to
$\mathbf W/\langle Av\rangle$. The image of $v\odot w$ becomes $v\odot Aw$, which is in the square of the line $\mathbf D/\langle Av\rangle$. For $w\notin\mathbf D$ the element $w\odot Aw$ is in this square only if $Aw\in\langle Av\rangle$. So $A\mathbf W\subset\langle Av\rangle$, and $A$ and $S$ have
rank one. A symmetric complex matrix of rank one is $S=TT^t$, and $t_x=\operatorname{tr}(P_{x+o}TT^t)=T^tP_{x+o}T$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:vector}]
Take $t_x$ as in Lemma~\ref{lem:roots}. Then $M(t)_{xy}=\gamma^{-1}t_xB_{xy}t_y$ for all $x,y$, by \eqref{eq:roots} for negative pairs and by the edge law for positive pairs. So $M(t)$ has the rank of $B$. By definition $B=Z\Omega Z^t+3500(F\mathbf1^t-\mathbf1F^t)$, where the rows of the
$136\times14$ matrix $Z$ are the $Z_x^t$. So the rank is at most $14+2=16$, and Proposition~\ref{prop:rank} gives $T$.

The identities of Lemma~\ref{lem:roots} that are in $\mathbf L$ hold as identities between analytic functions near the target of the witness, where all $J_x$ are different from zero. So they hold at the target. The correction of the signs and the rest of the proof are the same there.
\end{proof}

\begin{remark}\label{rem:counter}
The equations for the squares $B_{xy}^2$ alone do not imply \eqref{eq:roots}. Let $v\neq0$ and replace all $J_x$ by $(-1)^{[x,v]}J_x$, with the same $B$. The edge law remains true. But the ratio $B_{xy}J_z/(B_{yz}J_x)$ of the proof is multiplied by $(-1)^{[y,v]}$. So it is $-1$ for some pairs, and no choice of the square roots
satisfies \eqref{eq:roots}. This is the place where the proof uses the monodromy.
\end{remark}
\section{The calculations}\label{sec:calc}

The programs are in the folder \path{papers/classes/ancillary} of the repository named below and are run together by \texttt{run.sh}. They need Python with NumPy, SymPy, mpmath and python-flint. The table lists what each one contributes.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Program & Arithmetic & Used for\\
\midrule
\texttt{octonion}, \texttt{diagonal} & exact & tables, the Fano diagonal\\
\texttt{volume} & exact & Proposition~\ref{prop:volume}\\
\texttt{escape}, \texttt{null}, \texttt{boundary} & exact & Sections~\ref{sec:degree} and \ref{sec:branch}\\
\texttt{witness} & exact and balls & $136$ classes at one point\\
\texttt{octic}, \texttt{parity} & balls & Calculations~\ref{calc:octic}, \ref{calc:parity}\\
\texttt{rank\_divisor}, \texttt{fold} & prime, exact & Section~\ref{sec:monodromy}\\
\texttt{module}, \texttt{shift} & exact & Calculations~\ref{calc:descent}, \ref{calc:module}\\
\texttt{trace\_ball} & balls & Calculation~\ref{calc:trace}, Lemma~\ref{lem:cd}\\
\texttt{poles} & prime & Calculation~\ref{calc:symbols}\\
\texttt{gram}, \texttt{forms} & exact, prime & Calculations~\ref{calc:gram}, \ref{calc:pairing}\\
\texttt{arc\_labels} & balls & Calculation~\ref{calc:arc}\\
\texttt{arc\_exact}, \texttt{third\_exact} & exact & Calculation~\ref{calc:finite}(ii)\\
\texttt{stack} & prime & Calculation~\ref{calc:finite}(i)\\
\texttt{pasch} & exact & Calculation~\ref{calc:pasch}\\
\bottomrule
\end{tabular}
\end{center}
The files \texttt{geo}, \texttt{jets}, \texttt{roots}, \texttt{arcs} and \texttt{chart} are modules used by these programs: the octonion tables and the invariants, power series of the invariants, approximate solutions at the witness, the sixteen branches, and the chart at the escape.

\emph{Calculations modulo a prime.} They are used in one direction only. If a matrix over $\ZZ$, or over the rational numbers with denominators prime to $p$, has rank at least $r$ modulo $p$, then it has rank at least $r$. So its space of solutions has at most the dimension that is found modulo $p$. Whenever we need that solutions exist, they
are given explicitly and verified over $\QQ$. The equation \eqref{eq:scalar} for $\mathsf f_3$ is verified modulo several primes, together with a bound for the size of the integers. This is a proof over $\QQ$.

\emph{Calculations with balls.} They use interval arithmetic with midpoints and radii, including all rounding errors. In \texttt{parity.py} part of the final matrix products uses double precision with explicit bounds for the rounding errors instead. They are used to show that there is exactly one solution in a neighborhood, that a number is not zero, or that it is small. We never conclude from a small number that it is zero. The
exact values in Lemma~\ref{lem:cd} follow later from algebra.

\section*{Availability and use of AI}
\emph{Availability.} The programs and their data are in the folder \path{papers/classes/ancillary} of the author's own public repository
\begin{center}
\url{https://github.com/paglijoh-code/gap-algebras-three-forms}.
\end{center}

\emph{Use of AI.} The results were discovered with AI research tools directed by the author. The text of this paper and the programs were written mainly by AI tools. AI systems also searched the literature. Earlier written versions of the edge law and of the sixteen-vector theorem were refereed by a separate AI session. Several arguments were changed when this text was written, and the new text was then refereed again, by an AI session that had also refereed some of the earlier versions. It found no gap in the proofs and asked for small corrections, which
were made. All of this is AI review. It is not review by an outside expert.

The programs here and those of the refereeing sessions are \emph{not} two independent sets. The programs \texttt{poles}, \texttt{chart}, \texttt{jets}, \texttt{geo}, \texttt{stack}, \texttt{forms}, \texttt{arcs}, \texttt{arc\_exact}, \texttt{third\_exact}, \texttt{trace\_ball},
\texttt{rank\_divisor}, \texttt{parity} and part of \texttt{roots} were first written by a refereeing session, when it rebuilt calculations of the earlier versions, and were then adapted for this paper. The program \texttt{pasch} is adapted from an earlier version of the sixteen-vector theorem. The programs \texttt{escape} and \texttt{fold} are adapted from programs of earlier rounds of this project.
The refereeing session did not rebuild the following calculations. For them it read and ran the programs, and we do not claim a second implementation: \texttt{gram}, \texttt{fold}, \texttt{escape}, \texttt{witness}, \texttt{shift}, \texttt{module} (except that the $G_{ab}$ lie in $M$), the quartic $P$ in \texttt{forms}, and
the exact parts of \texttt{arc\_exact} and \texttt{third\_exact}. For \texttt{octic} and \texttt{arc\_labels} its own check was made in double precision only.

\emph{Reading.} The author has read the abstract and the introduction, and relies on checks by AI systems for the rest. No person has checked the proofs line by line. There has been no peer review by a journal.

\emph{Formal proof.} The theorems of this paper are not formalized.

\end{document}